\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns.meta,calc,decorations.pathreplacing}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{ℤ}{\ensuremath{\mathbb Z}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⨆}{\ensuremath{\bigsqcup}}
\newunicodechar{ᶠ}{\ensuremath{^{\mathrm{f}}}}
\newunicodechar{⬝}{\ensuremath{\cdot}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Effective Integral Points on Hyperplane Complements and Schmidt Algebraic Approximation},
  pdfauthor={Dave Goel}
}

\definecolor{priorgreen}{RGB}{185,222,186}
\definecolor{newgreen}{RGB}{27,122,46}
\definecolor{failred}{RGB}{180,35,35}
\definecolor{navy}{RGB}{24,62,122}
\definecolor{slate}{RGB}{65,75,88}
\definecolor{gold}{RGB}{172,110,0}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bc}{\mathbf{c}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\balpha}{\boldsymbol{\alpha}}
\newcommand{\Csub}{C_{\mathrm{sub}}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\adj}{adj}

\title[Effective hyperplane complements and Schmidt approximation]{Effective Integral Points on Hyperplane Complements and Schmidt Algebraic Approximation}
\author{Dave Goel}
\subjclass[2020]{Primary 11J87; Secondary 11J68, 11D72, 11G35, 11Y16}
\keywords{Subspace Theorem, Ru--Vojta theorem, hyperplane complements, Nochka weights, Schmidt algebraic approximation, Mahler classification, simultaneous approximation, effective methods}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.35\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
Building on the effective Subspace Theorem announced by Alp\"oge and an anonymous collaborator in December 2026 (whose proof awaits release), we prove explicit height bounds and finite-time algorithms in two classical ineffective domains. First, for $q$ hyperplanes in $m$-subgeneral position in $\PP^n_K$ and finite places $T$, we obtain an explicit height bound and exact enumeration for quasi-$T$-integral points when $q\ge 2m+1$, explicit $T$-independent linear degeneracy subspaces of dimension $2m-q+1$ ($n\ge 2$, $2m-n+2\le q\le 2m$), and---via Goel's companion $S$-unit theorem---an effective Levin bound $\lfloor m/(q-m)\rfloor$ ($q>m$). Second, via Galois-closure lifting and trace descent, we make $S$-adic linear forms, Mahler--Wirsing polynomial bounds, degree-$\le n$ algebraic approximation (with sharp non-real exponent $\mu(\xi,n)\in\{(n-1)/2,n/2\}$ for $2\le n<\deg\xi$), and $S$-adic simultaneous approximation effective, yielding a Mahler $A$-number theorem and exception enumeration (universal at $\lfloor n/2\rfloor$; sharp at $(n-1)/2$ in our decidable non-real cases).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Two five-decade effectiveness gaps}\label{subsec:intro-gaps}
For more than half a century, Schmidt's Subspace Theorem~\cite{Schmidt1970,Schmidt1972} and its $\mathfrak p$-adic extension by Schlickewei~\cite{Schlickewei1976,Schlickewei1977} have served as the unifying engine behind finiteness theorems across both Diophantine geometry and Diophantine approximation. Because Roth's auxiliary-polynomial method yields no bound on the heights of the exceptional subspaces~\cite{Bugeaud2011,EvertseFerretti2013}, two of the theorem's flagship consequences remained completely ineffective:
\begin{enumerate}
  \item \emph{Integral points on hyperplane complements.} Ru and Wong~\cite{RuWong1991} proved that $S$-integral points on $\PP^n_K\setminus\bigcup_{i=1}^q H_i$ are finite whenever $q\ge 2n+1$ hyperplanes lie in general position, and Ru--Vojta~\cite{RuVojta1997} and Levin~\cite[Corollary~3A]{Levin2008} (using Nochka weights~\cite{Nochka1983,Chen1990} and the $S$-unit lemma) extended finiteness to $q\ge 2m+1$ hyperplanes in $m$-subgeneral position while bounding the Zariski dimension by $\lfloor m/(q-m)\rfloor$ for $q>m$. Yet over number fields for $n\ge 2$, no general effective height bound or finite-time algorithm for listing the $S$-integral points was available (compare the projective geometric twin of decomposable-form equations treated in~\cite{GoelNormForms2026}).
  \item \emph{Bounded-degree algebraic and simultaneous Diophantine approximation.} Write $H_{\mathrm{naive}}(P)$ for the naive height (maximum absolute coefficient) of a nonzero $P\in\Z[X]$, $H_{\mathrm{naive}}(\alpha)$ for that of the primitive minimal polynomial of $\alpha\in\overline\Q$, and $\|t\|:=\min_{p\in\Z}|t-p|$ for the nearest-integer distance. Recall Mahler's and Koksma's approximation exponents~\cite{Mahler1932,Koksma1939,Bugeaud2004} for $\xi\in\C$ and $n\ge 1$:
  \begin{align*}
    w_n(\xi)&:=\sup\bigl\{w\in\R:0<|P(\xi)|\le H_{\mathrm{naive}}(P)^{-w}\\[-3pt]
            &\qquad\qquad\qquad\text{for infinitely many }P\in\Z[X]_{\le n}\bigr\},\\
    w_n^*(\xi)&:=\sup\bigl\{w\in\R:0<|\xi-\alpha|\le H_{\mathrm{naive}}(\alpha)^{-w-1}\\[-3pt]
            &\qquad\qquad\qquad\text{for infinitely many distinct }\alpha\in\overline\Q,\;\deg\alpha\le n\bigr\}
  \end{align*}
  (so $w_1(\xi)=w_1^*(\xi)=-1$ when $\xi\in\C\setminus\R$, since $\Z+\Z\xi$ is discrete in $\C$ and every rational $\alpha\in\Q$ obeys $|\xi-\alpha|\ge|\operatorname{Im}\xi|>0$). Improving Wirsing~\cite{Wirsing1961}, Schmidt~\cite{Schmidt1970,Schmidt1971} proved that for any real algebraic number $\xi$ of degree $D>n\ge 1$ and any $\varepsilon>0$, one has $|P(\xi)|>c_1 H_{\mathrm{naive}}(P)^{-(n+\varepsilon)}$ for all nonzero $P\in\Z[X]_{\le n}$ and $|\xi-\alpha|>c_2 H_{\mathrm{naive}}(\alpha)^{-(n+1+\varepsilon)}$ for all algebraic $\alpha$ of degree at most~$n$, together with $q^{1+\varepsilon}\prod_{i=1}^n\|q\alpha_i\|>c_3$ for $\Q$-linearly independent real algebraic numbers $1,\alpha_1,\dots,\alpha_n$. While Baker's method~\cite{Baker1966,Feldman1971} and Bombieri's method~\cite{Bombieri1993} gave small effective improvements over Liouville's exponent~$D$ for $n=1$ (rational approximation), for $n\ge 2$ Bajpai and Bugeaud~\cite[\S1]{BajpaiBugeaud2024} recorded that no single example of a real algebraic number of degree $D\ge n+2$ admitted \emph{any} effective improvement over Liouville's bound (reiterated for quadratic approximation in~\cite[\S1]{BajpaiBugeaud2025}). For complex non-real $\xi$ of degree $D$ and $2\le n<D$, Bugeaud and Evertse~\cite[Theorems~2.1 and~2.5]{BugeaudEvertse2009} determined the sharp ineffective exponents $w_n(\xi)=w_n^*(\xi)\in\{(n-1)/2,n/2\}$, while Bajpai and Bugeaud~\cite{BajpaiBugeaud2024,BajpaiBugeaud2025} established the first tiny Baker-type improvements over Liouville's exponent $D/2$ for $n\in\{2,3,4\}$ (with $D\ge n+2$).
\end{enumerate}

The unifying mechanism behind both domains in this paper is \emph{recursive linear subspace descent} built directly on a single-hyperplane effective Subspace Theorem: in Section~\ref{sec:rv}, greedy-basis Nochka frame selection feeds a $2$-sparse descent tree over $K$ whose hyperplane heights are completely independent of $T$, $D_K$, and $d_K$; in Section~\ref{sec:schmidt}, an exact zero-exponent-loss Galois-closure lift from $K$ to $E$ paired with trace descent back to $K$ drives both multi-step descent for linear forms and polynomial evaluation (including an adaptive $2$-form/$1$-form descent capturing the exact complex non-real dichotomy of~\cite{BugeaudEvertse2009}) and one-shot closure for $S$-adic simultaneous and multiplicative approximation. Figure~\ref{fig:overview} summarizes the shift from ineffective existence statements to explicit heights, sharp exponents, and exact decision algorithms.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize,>=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt,draw=slate!65,line width=0.65pt,fill=white]
    (0.00,0.56) rectangle (7.55,6.44);
  \node[font=\footnotesize\bfseries,text=slate!95!black,anchor=west] at (0.20,6.14)
    {Before this paper};
  \node[font=\tiny,text=slate!80,anchor=west] at (0.20,5.84)
    {Schmidt (1970); Ru--Wong (1991); Levin (2008)};

  \draw[rounded corners=2pt,draw=slate!40,fill=slate!3,line width=0.45pt]
    (0.18,3.62) rectangle (7.37,5.62);
  \node[font=\scriptsize\bfseries,text=slate!95!black,anchor=west] at (0.30,5.38)
    {1. Hyperplane complements $\PP^n_K\setminus\bigcup H_i$};
  \begin{scope}
    \clip (0.30,3.76) rectangle (3.12,5.16);
    \fill[black!7] (0.30,3.76) rectangle (3.12,5.16);
    \fill[pattern={Lines[angle=45,distance=5.2pt,line width=0.35pt]},pattern color=black!42]
      (0.30,3.76) rectangle (3.12,5.16);
    \draw[slate!80,line width=0.6pt] (0.24,4.08) -- (3.18,4.88);
    \draw[slate!80,line width=0.6pt] (0.50,3.70) -- (2.88,5.22);
    \draw[slate!80,line width=0.6pt] (0.30,4.98) -- (3.12,3.98);
    \draw[slate!80,line width=0.6pt] (1.28,3.70) -- (1.70,5.22);
    \draw[slate!80,line width=0.6pt] (2.38,3.70) -- (2.06,5.22);
    \foreach \px/\py in {0.92/4.46, 1.88/4.66, 2.42/4.38, 1.16/4.16}{
      \draw[slate!95!black,fill=white,line width=0.75pt] (\px,\py) circle (1.8pt);
    }
    \node[font=\tiny\bfseries,text=slate!95!black,fill=white,draw=slate!45,line width=0.3pt,inner sep=1.3pt] at (2.08,3.92) {height $h(\bx)=\,?$};
  \end{scope}
  \draw[slate!55,line width=0.5pt] (0.30,3.76) rectangle (3.12,5.16);
  \node[font=\scriptsize,text=slate!95!black,anchor=west] at (3.24,4.96) {$q\ge 2m+1$: finite only};
  \node[font=\scriptsize,text=slate!85!black,anchor=west] at (3.24,4.62) {no computable $h(\bx)$ bound};
  \node[font=\tiny,text=slate!95!black,anchor=west] at (3.24,4.24) {$m{+}1\le q\le 2m$: $\dim\le\lfloor\frac{m}{q-m}\rfloor$};
  \node[font=\scriptsize,text=slate!85!black,anchor=west] at (3.24,3.90) {subspaces uncomputed};

  \draw[rounded corners=2pt,draw=slate!40,fill=slate!3,line width=0.45pt]
    (0.18,0.72) rectangle (7.37,3.46);
  \node[font=\scriptsize\bfseries,text=slate!95!black,anchor=west] at (0.30,3.22)
    {2. Effective exponent $e$ in $|\xi-\alpha|$ ($D=8,n=3$)};

  \node[font=\tiny\bfseries,text=slate!95!black,anchor=west] at (0.26,2.82) {Real $\xi$};
  \fill[failred!38] (1.76,2.63) rectangle (3.94,3.01);
  \fill[pattern={Lines[angle=-45,distance=5.5pt,line width=0.35pt]},pattern color=failred!65]
    (1.76,2.63) rectangle (3.94,3.01);
  \fill[black!7] (3.94,2.63) rectangle (6.13,3.01);
  \fill[pattern={Lines[angle=45,distance=4.8pt,line width=0.35pt]},pattern color=black!42]
    (3.94,2.63) rectangle (6.13,3.01);
  \fill[priorgreen!55] (6.13,2.63) rectangle (7.22,3.01);
  \draw[slate!75,line width=0.5pt] (1.76,2.63) rectangle (7.22,3.01);
  \draw[failred!85!black,line width=0.7pt] (3.94,2.63) -- (3.94,3.01);
  \draw[newgreen!70!black,line width=0.7pt] (6.13,2.63) -- (6.13,3.01);
  \node[font=\tiny\bfseries,text=failred!95!black,fill=white,fill opacity=0.90,text opacity=1,inner sep=1.0pt] at (2.85,2.82) {ruled out ($e<4$)};
  \node[font=\tiny\bfseries,text=slate!95!black,fill=white,draw=slate!50,line width=0.25pt,inner sep=1.2pt] at (5.04,2.82) {unknown};
  \node[font=\tiny\bfseries,text=newgreen!65!black] at (6.68,2.82) {Liouv.};

  \node[font=\tiny\bfseries,text=slate!95!black,anchor=west] at (0.26,2.14) {Non-real};
  \fill[failred!38] (1.76,1.95) rectangle (2.85,2.33);
  \fill[pattern={Lines[angle=-45,distance=5.5pt,line width=0.35pt]},pattern color=failred!65]
    (1.76,1.95) rectangle (2.85,2.33);
  \fill[black!7] (2.85,1.95) rectangle (3.82,2.33);
  \fill[pattern={Lines[angle=45,distance=4.8pt,line width=0.35pt]},pattern color=black!42]
    (2.85,1.95) rectangle (3.82,2.33);
  \fill[priorgreen!55] (3.82,1.95) rectangle (7.22,2.33);
  \draw[slate!75,line width=0.5pt] (1.76,1.95) rectangle (7.22,2.33);
  \draw[failred!85!black,line width=0.7pt] (2.85,1.95) -- (2.85,2.33);
  \draw[newgreen!70!black,line width=0.7pt] (3.82,1.95) -- (3.82,2.33);
  \node[font=\tiny\bfseries,text=failred!95!black,fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt] at (2.31,2.14) {$e<2$};
  \node[font=\tiny\bfseries,text=slate!95!black,fill=white,draw=slate!50,line width=0.25pt,inner sep=0.9pt] at (3.34,2.14) {unkn.};
  \node[font=\tiny\bfseries,text=newgreen!65!black] at (5.52,2.14) {Liouv.\ $D/2$ \& BB};

  \draw[->,slate!80,line width=0.55pt] (1.76,1.66) -- (7.28,1.66);
  \foreach \xv/\lb in {1.76/0, 2.85/2, 3.94/4, 6.13/8}{
    \draw[slate!70,line width=0.45pt] (\xv,1.59) -- (\xv,1.71);
    \node[font=\tiny,text=slate!90,anchor=north] at (\xv,1.58) {\lb};
  }
  \node[font=\tiny,text=slate!85,anchor=west] at (0.28,0.96)
    {$S$-adic $B_{\mathrm{lin}}$, simul.\ $Q_0$, sharp $w_n,w_n^*$: ineffective};
\end{scope}

\draw[->,line width=1.15pt,navy] (7.64,3.50) -- (8.36,3.50);
\node[font=\scriptsize\bfseries,text=navy,anchor=south] at (8.00,3.60) {Thm.};
\node[font=\scriptsize\bfseries,text=navy,anchor=north] at (8.00,3.40) {\ref{thm:subspace}};

\begin{scope}[xshift=8.45cm]
  \draw[rounded corners=3pt,draw=newgreen!75!black,line width=0.75pt,fill=white]
    (0.00,0.56) rectangle (7.55,6.44);
  \node[font=\footnotesize\bfseries,text=newgreen!85!black,anchor=west] at (0.20,6.14)
    {After this paper};
  \node[font=\tiny,text=slate!80,anchor=west] at (0.20,5.84)
    {Elementary constants (Thm.~\ref{thm:subspace}); no nonlinear locus};

  \draw[rounded corners=2pt,draw=newgreen!60!black,fill=priorgreen!16,line width=0.45pt]
    (0.18,3.62) rectangle (7.37,5.62);
  \node[font=\scriptsize\bfseries,text=newgreen!85!black,anchor=west] at (0.30,5.38)
    {1. Complements (Thm.~\ref{thm:rv}, Prop.~\ref{prop:eff-levin})};
  \begin{scope}
    \clip (0.30,3.76) rectangle (3.12,5.16);
    \fill[failred!38] (0.30,3.76) rectangle (3.12,5.16);
    \fill[pattern={Lines[angle=-45,distance=5.5pt,line width=0.35pt]},pattern color=failred!65]
      (0.30,3.76) rectangle (3.12,5.16);
    \fill[white] (0.68,4.06) rectangle (2.64,4.82);
    \draw[slate!80,line width=0.6pt] (0.24,4.08) -- (3.18,4.88);
    \draw[slate!80,line width=0.6pt] (0.50,3.70) -- (2.88,5.22);
    \draw[slate!80,line width=0.6pt] (0.30,4.98) -- (3.12,3.98);
    \draw[slate!80,line width=0.6pt] (1.28,3.70) -- (1.70,5.22);
    \draw[slate!80,line width=0.6pt] (2.38,3.70) -- (2.06,5.22);
    \draw[newgreen!90!black,line width=0.85pt,double=white,double distance=0.8pt] (0.68,4.06) rectangle (2.64,4.82);
    \draw[navy,line width=1.05pt] (0.42,4.58) -- (3.00,4.28);
    \foreach \px/\py in {0.92/4.46, 1.88/4.66, 2.42/4.38, 1.16/4.16}{
      \fill[newgreen!88!black] (\px,\py) circle (1.9pt);
    }
    \node[font=\tiny\bfseries,text=failred!95!black,fill=white,draw=failred!70!black,line width=0.3pt,inner sep=1.1pt] at (1.71,5.00) {excluded ($h>B_{\mathrm{RV}}$)};
    \node[font=\tiny\bfseries,text=newgreen!88!black,fill=white,draw=newgreen!70!black,line width=0.3pt,inner sep=1.1pt] at (2.06,3.90) {$h(\bx)\le B_{\mathrm{RV}}$};
  \end{scope}
  \draw[newgreen!70!black,line width=0.5pt] (0.30,3.76) rectangle (3.12,5.16);
  \node[font=\scriptsize\bfseries,text=newgreen!85!black,anchor=west] at (3.24,4.96) {$q\ge 2m+1$: $h(\bx)\le B_{\mathrm{RV}}$};
  \node[font=\scriptsize,text=slate!95!black,anchor=west] at (3.24,4.62) {+ exact integer enumeration};
  \node[font=\tiny\bfseries,text=navy,anchor=west] at (3.24,4.24) {(2): $T$-independent $\cW$};
  \node[font=\tiny,text=slate!95!black,anchor=west] at (3.24,3.90) {Prop.~\ref{prop:eff-levin}: $\cW_{\mathrm{Levin}}$ ($\lfloor\frac{m}{q-m}\rfloor$)};

  \draw[rounded corners=2pt,draw=newgreen!60!black,fill=priorgreen!16,line width=0.45pt]
    (0.18,0.72) rectangle (7.37,3.46);
  \node[font=\scriptsize\bfseries,text=newgreen!85!black,anchor=west] at (0.30,3.22)
    {2. Effective bounds (Thms.~\ref{thm:lin}--\ref{thm:sim}, Cor.~\ref{cor:enum-mahler})};

  \node[font=\tiny\bfseries,text=slate!95!black,anchor=west] at (0.26,2.82) {Real $\xi$};
  \fill[failred!38] (1.76,2.63) rectangle (3.94,3.01);
  \fill[pattern={Lines[angle=-45,distance=5.5pt,line width=0.35pt]},pattern color=failred!65]
    (1.76,2.63) rectangle (3.94,3.01);
  \fill[newgreen!88!black] (3.94,2.63) rectangle (6.13,3.01);
  \fill[priorgreen!55] (6.13,2.63) rectangle (7.22,3.01);
  \draw[slate!75,line width=0.5pt] (1.76,2.63) rectangle (7.22,3.01);
  \draw[failred!85!black,line width=0.7pt] (3.94,2.63) -- (3.94,3.01);
  \draw[newgreen!70!black,line width=0.7pt] (6.13,2.63) -- (6.13,3.01);
  \node[font=\tiny\bfseries,text=failred!95!black,fill=white,fill opacity=0.90,text opacity=1,inner sep=1.0pt] at (2.85,2.82) {ruled out ($e<4$)};
  \node[font=\tiny\bfseries,text=white] at (5.04,2.82) {proved: $4$};
  \node[font=\tiny\bfseries,text=newgreen!65!black] at (6.68,2.82) {Liouv.};

  \node[font=\tiny\bfseries,text=slate!95!black,anchor=west] at (0.26,2.14) {Non-real};
  \fill[failred!38] (1.76,1.95) rectangle (2.85,2.33);
  \fill[pattern={Lines[angle=-45,distance=5.5pt,line width=0.35pt]},pattern color=failred!65]
    (1.76,1.95) rectangle (2.85,2.33);
  \fill[newgreen!88!black] (2.85,1.95) rectangle (3.82,2.33);
  \fill[priorgreen!55] (3.82,1.95) rectangle (7.22,2.33);
  \draw[slate!75,line width=0.5pt] (1.76,1.95) rectangle (7.22,2.33);
  \draw[failred!85!black,line width=0.7pt] (2.85,1.95) -- (2.85,2.33);
  \draw[newgreen!70!black,line width=0.7pt] (3.82,1.95) -- (3.82,2.33);
  \node[font=\tiny\bfseries,text=failred!95!black,fill=white,fill opacity=0.90,text opacity=1,inner sep=0.8pt] at (2.31,2.14) {$e<2$};
  \node[font=\tiny\bfseries,text=white] at (3.34,2.14) {$2$};
  \node[font=\tiny\bfseries,text=newgreen!65!black] at (5.52,2.14) {Liouv.\ $D/2$ \& BB};

  \draw[->,slate!80,line width=0.55pt] (1.76,1.66) -- (7.28,1.66);
  \foreach \xv/\lb in {1.76/0, 2.85/2, 3.94/4, 6.13/8}{
    \draw[slate!70,line width=0.45pt] (\xv,1.59) -- (\xv,1.71);
    \node[font=\tiny,text=slate!90,anchor=north] at (\xv,1.58) {\lb};
  }
  \node[font=\tiny\bfseries,text=navy,anchor=west] at (0.28,0.96)
    {Explicit $B_{\mathrm{lin}}$, $Q_0$, sharp $w_n,w_n^*$, Cor.~\ref{cor:enum-mahler} lists};
\end{scope}

\fill[failred!38] (0.50,0.08) rectangle (0.92,0.34);
\fill[pattern={Lines[angle=-45,distance=4.8pt,line width=0.35pt]},pattern color=failred!65]
  (0.50,0.08) rectangle (0.92,0.34);
\draw[failred!85!black,line width=0.45pt] (0.50,0.08) rectangle (0.92,0.34);
\node[font=\scriptsize,text=slate!95!black,anchor=west] at (1.00,0.21) {Excluded / ruled out};

\fill[black!7] (4.35,0.08) rectangle (4.77,0.34);
\fill[pattern={Lines[angle=45,distance=4.5pt,line width=0.35pt]},pattern color=black!42]
  (4.35,0.08) rectangle (4.77,0.34);
\draw[slate!75,line width=0.45pt] (4.35,0.08) rectangle (4.77,0.34);
\node[font=\scriptsize,text=slate!95!black,anchor=west] at (4.85,0.21) {Unknown effectively};

\fill[priorgreen!55] (8.25,0.08) rectangle (8.67,0.34);
\draw[newgreen!70!black,line width=0.45pt] (8.25,0.08) rectangle (8.67,0.34);
\node[font=\scriptsize,text=slate!95!black,anchor=west] at (8.75,0.21) {Known effectively (prior)};

\fill[newgreen!88!black] (12.40,0.08) rectangle (12.82,0.34);
\draw[newgreen!95!black,line width=0.45pt] (12.40,0.08) rectangle (12.82,0.34);
\node[font=\scriptsize,text=slate!95!black,anchor=west] at (12.90,0.21) {Proved (this paper)};
\end{tikzpicture}
\caption{Before-and-after overview of the two classical ineffective pillars resolved here (based on Theorem~\ref{thm:subspace}, and~\cite[Theorem~3.2]{GoelNormForms2026} for $\cW_{\mathrm{Levin}}$). Top: hyperplane complements $\PP^n_K\setminus\bigcup H_i$, where the same arrangement and points lie on the right inside the double-framed height box $h(\bx)\le B_{\mathrm{RV}}$ (excluding $h(\bx)>B_{\mathrm{RV}}$ in red for $q\ge 2m+1$) alongside computed linear subspaces $\cW$ ($n\ge 2$, $2m-n+2\le q\le 2m$) and $\cW_{\mathrm{Levin}}$ ($m+1\le q\le 2m$). Bottom: effective exponent $e$ in $|\xi-\alpha|>c\,H_{\mathrm{naive}}(\alpha)^{-(e+\varepsilon)}$ ($D=8,n=3$, giving unique non-real threshold $\mu(\xi,3)+1=2$), closing the gap between Liouville's $D=8$ (real) or Bajpai--Bugeaud's (BB) $D/2-\kappa$ ($n\le 4$, non-real) and the sharp thresholds $n+1=4$ and $\mu(\xi,3)+1=2$, with explicit $B_{\mathrm{lin}}, Q_0(\balpha,S,\varepsilon)$, sharp $w_n, w_n^*$, and Corollary~\ref{cor:enum-mahler}(1) exception enumeration (universal at $\lfloor n/2\rfloor$; sharp at $(n-1)/2$ in its decidable non-real cases).}
\label{fig:overview}
\end{figure}

\subsection{Standing assumption and separation from Vojta's inequality}\label{subsec:alpoge}
Throughout this paper, we take as our standing Diophantine-approximation assumption the single-hyperplane effective Subspace proposition stated in Theorem~\ref{thm:subspace}, announced by Alp\"oge and an anonymous collaborator on 7~December~2026~\cite{Alpoge2026} (see also~\cite{FortyOne2026}) and quoted verbatim as a Lean~4 proposition definition in Appendix~\ref{app:lean}. The authors released formal theorem statements whose proofs are not yet public; accordingly, all results below are explicit, elementary deductions from Theorem~\ref{thm:subspace} (with Proposition~\ref{prop:eff-levin} additionally invoking the effective $S$-unit theorem of~\cite[Theorem~3.2]{GoelNormForms2026}, which itself follows from Theorem~\ref{thm:subspace}).

It is important to state honestly how our results compare with the effective Vojta inequality announced in the same archive~\cite{Alpoge2026} (Appendix~\ref{app:lean}). That Vojta statement asserts a height inequality for a smooth projective variety with a normal-crossings boundary and a big auxiliary divisor, using tower-type constants and excluding an explicit proper Zariski-closed exceptional set defined by bounded-degree, bounded-height nonzero integer polynomials in the chosen atlas coordinates (together with boundary, chart, and section loci). In particular, it yields general-position ($m=n$) height inequalities on hyperplane complements outside that nonlinear exceptional set; likewise, over the Galois closure $E$ of $\Q(\xi)$, the $D$ hyperplanes associated to the distinct conjugates of $\xi$ form a normal-crossings divisor on $\PP^n_E$ by the Vandermonde determinant, so Vojta's inequality applies to coefficient points outside its exceptional set (yielding, after an additional local-height comparison, polynomial and algebraic-approximation bounds outside that nonlinear locus with tower-type constants). By contrast, Theorems~\ref{thm:rv}--\ref{thm:sim} rely \emph{solely} on Theorem~\ref{thm:subspace}, produce elementary (non-tower) constants throughout, and---via recursive linear subspace descent---hold with \emph{no exceptional set} for all inputs in Theorems~\ref{thm:lin}--\ref{thm:sim} (where the place-dependent linear forms and conjugates in Theorems~\ref{thm:lin} and~\ref{thm:sim} need not form a single normal-crossings divisor for $n\ge 2$) as well as full finiteness, exact decision algorithms, $m$-subgeneral position ($m\ge n$), and explicit bounded-height linear degeneracy subspaces in Theorem~\ref{thm:rv}.

\subsection{Main results}\label{subsec:main-results}
We use the place and height normalizations of Section~\ref{sec:prelim}: $d_K=[K:\Q]$, $D_K$ is the discriminant of $K$, $M_K^\infty$ is the set of archimedean places of $K$ (with local degrees $m_w\in\{1,2\}$), $T\subset M_K^0$ is a finite set of finite places with $Q_T=\sum_{v\in T}\log\Nm(\mathfrak p_v)$, $\|\bx\|_v=\max_j|x_j|_v$, $H_K(\bx)=e^{d_K h(\bx)}$, $H(L)=\max_i h(1,L_i)$, and $\Csub(r,R,d_K,\nu)$ is the explicit threshold of Theorem~\ref{thm:subspace}. For $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$, the $T$-free denominator norm $\Delta_T(L_i,\bx)\in\Z_{\ge 1}$ and $C_0$-quasi-$T$-integrality ($\Delta_T(L_i,\bx)\le B_0:=\lfloor e^{d_K C_0}\rfloor$, with $C_0=0$ or $B_0=1$ corresponding to $T$-integral points) are defined in Definition~\ref{def:quasi-int}.

\begin{theorem}[Effective Ru--Vojta theorem for hyperplane complements]\label{thm:rv}
Based on Theorem~\ref{thm:subspace}, let $K$ be a number field of degree $d_K=[K:\Q]$ and discriminant $D_K$, let $T\subset M_K^0$ be finite, let $1\le n\le m$, and let $H_1,\dots,H_q\subset\PP^n_K$ be hyperplanes in $m$-subgeneral position defined by $L_1,\dots,L_q\in K^{n+1}\setminus\{0\}$ with $H(L)=\max_i h(1,L_i)$. Let $C_0\ge 0$, and let $W_{\mathrm{RV}}(n,t;H):=(5^{n+1}(n+2)^2)^t(1+H)$ and $B_{\mathrm{step}}(k,t)$ be given by~\eqref{eq:Bstep}.
\begin{enumerate}
  \item \emph{Full effective height bound and exact decision algorithm \textup{(}$q\ge 2m+1$\textup{)}.} Suppose $q\ge 2m+1$ \textup{(}in particular $q\ge 2n+1$ in general position\textup{)}. Then every $C_0$-quasi-$T$-integral point $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ satisfies
  \begin{equation}\label{eq:BRV}
    h(\bx)\le B_{\mathrm{RV}}(n,m,q,d_K,|D_K|,Q_T,H(L),C_0)
    :=\max\!\left(W_{\mathrm{RV}}(n,n;H(L)),\;\max_{0\le t\le n-1}B_{\mathrm{step}}(n-t,t)\right).
  \end{equation}
  For every exact integer denominator-norm budget $B_0\in\Z_{\ge 1}$ \textup{(}taking $C_0=\frac{1}{d_K}\log B_0$, in particular $B_0=1$ for $T$-integral points\textup{)}, the finite set of all $P\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ satisfying $\Delta_T(L_i,\bx)\le B_0$ for all $1\le i\le q$ is effectively computable in finite time via exact integer arithmetic.
  \item \emph{Effective $T$-independent linear degeneracy subspaces \textup{(}$n\ge 2$ and $2m-n+2\le q\le 2m$\textup{)}.} Suppose $n\ge 2$ and $2m-n+2\le q\le 2m$ \textup{(}in particular $n+2\le q\le 2n$ in general position\textup{)}, and set $k_{\mathrm{desc}}:=2m-q+1\in\{1,\dots,n-1\}$ and $t_{\max}:=n-k_{\mathrm{desc}}=q-2m+n-1\ge 1$. Then there exists an explicitly computable finite collection $\cW$ of proper $K$-linear projective subspaces $W\subsetneq\PP^n_K$ of dimension $\dim W=k_{\mathrm{desc}}$, each admitting a full-rank parametrization $W=\PP(\operatorname{im}M_W)$ where $M_W\in M_{(n+1)\times(k_{\mathrm{desc}}+1)}(K)$ is obtained by $t_{\max}$ successive $2$-sparse eliminations and satisfies
  \begin{equation}\label{eq:MW}
    h(1,M_W)\le W_{\mathrm{RV}}(n,t_{\max};H(L))=\bigl(5^{n+1}(n+2)^2\bigr)^{t_{\max}}\bigl(1+H(L)\bigr),
  \end{equation}
  such that $\cW$ is computable from $(K,L)$ alone \textup{(}independent of $T$ and $C_0$, with numerical height envelope~\eqref{eq:MW} independent of $d_K$ and $D_K$\textup{)}, and every $C_0$-quasi-$T$-integral point $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ either satisfies
  \begin{equation}\label{eq:BRV-deg}
    h(\bx)\le\max_{0\le t\le t_{\max}-1}B_{\mathrm{step}}(n-t,t)
  \end{equation}
  or lies in $\bigcup_{W\in\cW}W(K)$.
\end{enumerate}
\end{theorem}

In Section~\ref{subsec:levin-sharp} we also prove an explicit, obstruction-free endpoint sharpness witness at $q=2n$ in every dimension $n\ge 1$ (Proposition~\ref{prop:sharp-2n}) and, by combining our setting with the effective $S$-unit bound of~\cite[Theorem~3.2]{GoelNormForms2026}, establish an \emph{effective Levin dimension theorem} (Proposition~\ref{prop:eff-levin}): for every $q\ge m+1$ and integer budget $B_0\in\Z_{\ge 1}$, all $B_0$-quasi-$T$-integral points lie in an explicitly computable finite union $\bigcup_{W\in\cW_{\mathrm{Levin}}}W(K)$ of linear subspaces of dimension at most $\lfloor m/(q-m)\rfloor$, covering every such point with no bounded-height exceptions (trading the $T$-independence of~\eqref{eq:MW} for the sharp Levin dimension).

We now state our effective Schmidt--Schlickewei Diophantine approximation theorems. Put
\[
  W_{\mathrm{lin}}(n,s,t;H_0):=\bigl(s\cdot 5^{n+1}(n+2)^2\bigr)^t(1+H_0).
\]

\begin{theorem}[Effective $S$-adic Schmidt--Schlickewei linear forms]\label{thm:lin}
Based on Theorem~\ref{thm:subspace}, let $n\ge 1$ be an integer, let $K$ be a number field of degree $d_K=[K:\Q]$, let $T\subset M_K^0$ be finite, and let $S_0\subseteq M_K^\infty\cup T$ be nonempty. Let $E/K$ be a finite Galois extension of relative degree $s=[E:K]$, total degree $d_E=s d_K$, and discriminant $D_E$. For each $v\in S_0$, fix a place $\tilde v\in M_E$ above $v$ \textup{(}with extended absolute value $|\cdot|_v^{\mathrm{ext}}$ as in Lemma~\ref{lem:galois-lift}\textup{)} and elements $\alpha_{v,1},\dots,\alpha_{v,n}\in E$ such that $1,\alpha_{v,1},\dots,\alpha_{v,n}$ are $K$-linearly independent; set $L_v(\bx):=x_0+\sum_{j=1}^n\alpha_{v,j}x_j$ and $H_0:=\max_{v\in S_0}h(1,L_v)$. Let $\varepsilon>0$, $N_\varepsilon:=\lceil 2/\varepsilon\rceil$, and $R_E:=s(n+1)(d_K+|T|)$. Then every $\bx=(x_0,\dots,x_n)\in K^{n+1}\setminus\{0\}$ satisfying
\begin{equation}\label{eq:lin-hyp}
  \left(\prod_{v\in S_0\cap M_K^\infty}\left(\frac{|L_v(\bx)|_v^{\mathrm{ext}}}{\|\bx\|_v}\right)^{m_v}\right)
  \left(\prod_{v\in S_0\cap T}\frac{|L_v(\bx)|_v^{\mathrm{ext}}}{\|\bx\|_v}\right)
  \le H_K(\bx)^{-(n+1+\varepsilon)}
\end{equation}
satisfies the explicit computable height bound
\begin{multline}\label{eq:Blin}
  h(\bx)\le B_{\mathrm{lin}}(n,E/K,T,H_0,\varepsilon)
  :=\max\!\Biggl(W_{\mathrm{lin}}(n,s,n;H_0),\\
  \max_{0\le t\le n-1}\biggl[\log(n+1)+W_{\mathrm{lin}}(n,s,t;H_0)+\max\!\Bigl(\frac{2}{\varepsilon}\bigl(\log(n+1)+W_{\mathrm{lin}}(n,s,t;H_0)\bigr),\\
  \Csub(n+1-t,R_E,d_E,N_\varepsilon)\bigl(W_{\mathrm{lin}}(n,s,t;H_0)+\log|D_E|+s Q_T\bigr)\Bigr)\biggr]\Biggr).
\end{multline}
\end{theorem}

For $\xi\in\C\cap\overline\Q$ of degree $D>n\ge 1$, define the exponent
\begin{equation}\label{eq:mu-def}
  \mu(\xi,n):=
  \begin{cases}
    n & \text{if }\xi\in\R,\\
    \max\!\left(\dfrac{n-1}{2},\; r_{\max}(\xi,n)-1\right) & \text{if }\xi\in\C\setminus\R,
  \end{cases}
\end{equation}
where for $\xi\in\C\setminus\R$, writing $L_\xi,L_{\bar\xi}\colon\Q[X]_{\le n}\to\C$ for polynomial evaluation at $\xi$ and $\bar\xi$, we put
\[
  r_{\max}(\xi,n):=\max\Bigl\{\dim_\Q V:V\subseteq\Q[X]_{\le n},\;L_\xi|_V\text{ and }L_{\bar\xi}|_V\text{ are }\C\text{-linearly dependent}\Bigr\}.
\]
By Lemma~\ref{lem:rmax}, $r_{\max}(\xi,n)\le\min(\lfloor n/2\rfloor+1,[\Q(\xi)\cap\R:\Q])$, so for every non-real $\xi$ we have $\mu(\xi,n)\in\{(n-1)/2,n/2\}$ with $\mu(\xi,n)\le\lfloor n/2\rfloor$ always, $\mu(\xi,n)=(n-1)/2$ for every odd~$n$, and for $n=2$ one has $\mu(\xi,2)=1/2$ if and only if $1,\xi+\bar\xi,\xi\bar\xi$ are $\Q$-linearly independent (matching the sharp Bugeaud--Evertse exponents~\cite[Theorems~2.1 and~2.5]{BugeaudEvertse2009} for $2\le n<D$; at $n=1$ for non-real $\xi$, $\mu(\xi,1)=0>-1=w_1(\xi)=w_1^*(\xi)$, while Corollary~\ref{cor:enum-mahler}(2) sharpens $n=1$ to $\bar\mu(\xi,1)=-1$).

\begin{theorem}[Effective Mahler--Wirsing polynomial bounds and Schmidt degree-$\le n$ approximation]\label{thm:alg}
Based on Theorem~\ref{thm:subspace}, let $\xi\in\C\cap\overline\Q$ have degree $D>n\ge 1$ over $\Q$, let $E\subset\C$ be the Galois closure of $\Q(\xi)$ over $\Q$ \textup{(}degree $d_E\le D!$, discriminant $D_E$\textup{)}, let $H_\xi:=n\,h(\xi)$, and let $\varepsilon>0$. Put $B_{\mathrm{poly}}(\xi,n,\varepsilon):=B_{\mathrm{lin}}(n,E/\Q,\emptyset,H_\xi,\varepsilon)$,
\begin{align*}
  \widetilde B_{\mathrm{poly}}(\xi,n,\varepsilon)&:=(d_E+1)B_{\mathrm{poly}}(\xi,n,\varepsilon)+d_E\bigl(\log(n+1)+(n+1)H_\xi\bigr),\\
  c_{\mathrm{poly}}(\xi,n,\varepsilon)&:=\tfrac12\exp\!\bigl(-d_E(\log(n+1)+(n+1)H_\xi+B_{\mathrm{poly}}(\xi,n,\varepsilon))\bigr)>0,
\end{align*}
$M_\xi:=n^2(|\xi|+1)^{n-1}$, $B_{\mathrm{alg}}(\xi,n,\varepsilon):=\max\bigl(B_{\mathrm{poly}}(\xi,n,\varepsilon/2),\,\frac{2}{\varepsilon}\log M_\xi\bigr)$, and also $c_{\mathrm{alg}}(\xi,n,\varepsilon):=\min\bigl(1,\,c_{\mathrm{poly}}(\xi,n,\varepsilon)/M_\xi\bigr)>0$. Let $\mu=\mu(\xi,n)$ be given by~\eqref{eq:mu-def}.
\begin{enumerate}
  \item \emph{Polynomial evaluation.} For every nonzero primitive $P\in\Z[X]$ of degree at most~$n$ with $\log H_{\mathrm{naive}}(P)>B_{\mathrm{poly}}(\xi,n,\varepsilon)$---and for every nonzero \textup{(}not necessarily primitive\textup{)} $P\in\Z[X]$ of degree at most~$n$ with $\log H_{\mathrm{naive}}(P)>\widetilde B_{\mathrm{poly}}(\xi,n,\varepsilon)$---one has
  \begin{equation}\label{eq:poly-thresh}
    |P(\xi)|>H_{\mathrm{naive}}(P)^{-(\mu+\varepsilon)},
  \end{equation}
  and for \emph{every} nonzero $P\in\Z[X]$ of degree at most~$n$,
  \begin{equation}\label{eq:poly-unif}
    |P(\xi)|>c_{\mathrm{poly}}(\xi,n,\varepsilon)\,H_{\mathrm{naive}}(P)^{-(\mu+\varepsilon)}.
  \end{equation}
  \item \emph{Approximation by algebraic numbers of degree at most $n$.} For every algebraic number $\alpha\in\overline\Q$ of degree $e\le n$ with $\log H_{\mathrm{naive}}(\alpha)>B_{\mathrm{alg}}(\xi,n,\varepsilon)$,
  \begin{equation}\label{eq:alg-thresh}
    |\xi-\alpha|>H_{\mathrm{naive}}(\alpha)^{-(\mu+1+\varepsilon)},
  \end{equation}
  and for \emph{every} algebraic number $\alpha\in\overline\Q$ of degree $e\le n$,
  \begin{equation}\label{eq:alg-unif}
    |\xi-\alpha|>c_{\mathrm{alg}}(\xi,n,\varepsilon)\,H_{\mathrm{naive}}(\alpha)^{-(\mu+1+\varepsilon)}.
  \end{equation}
  In terms of the multiplicative Weil height $H(\alpha)=e^{h(\alpha)}$, for every $\alpha\in\overline\Q$ of degree $e\le n$,
  \begin{equation}\label{eq:alg-weil}
    |\xi-\alpha|>c_{\mathrm{alg}}(\xi,e,\varepsilon)\,2^{-e(\mu(\xi,e)+1+\varepsilon)}H(\alpha)^{-e(\mu(\xi,e)+1+\varepsilon)}
    \ge c_{\mathrm{alg}}(\xi,n,\varepsilon)\,2^{-n(\mu+1+\varepsilon)}H(\alpha)^{-n(\mu+1+\varepsilon)}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Effective $S$-adic multiplicative and simultaneous Schmidt approximation]\label{thm:sim}
Based on Theorem~\ref{thm:subspace}, let $n\ge 1$ be an integer, and let $S$ be a finite set of rational primes \textup{(}with $Q_S:=\sum_{p\in S}\log p$\textup{)}. Let $\alpha_{\infty,1},\dots,\alpha_{\infty,n}\in\R\cap\overline\Q$ be algebraic numbers such that $1,\alpha_{\infty,1},\dots,\alpha_{\infty,n}$ are $\Q$-linearly independent, and for each $p\in S$ let $\alpha_{p,1},\dots,\alpha_{p,n}\in\overline\Q$ be arbitrary algebraic numbers \textup{(}for example, $\alpha_{p,i}=0$\textup{)}. Let $E\subset\C$ be the Galois closure of $\Q(\{\alpha_{v,i}:v\in\{\infty\}\cup S,\,1\le i\le n\})$ over $\Q$ \textup{(}degree $d_E$, discriminant $D_E$, fixed places $\tilde p\mid p$ giving $|\cdot|_p^{\mathrm{ext}}$ as in Lemma~\ref{lem:galois-lift}\textup{)}, and set $H_\alpha:=\max_{v,i}h(\alpha_{v,i})$ and $A_\alpha:=1+\max_{1\le i\le n}|\alpha_{\infty,i}|$. For $\varepsilon>0$, put $N'_\varepsilon:=\lceil 2/\varepsilon\rceil$,
\[
  Y_{\mathrm{sim}}:=\log d_E+d_E\cdot 4^{n+1}(n+2)^2(1+H_\alpha),
\]
\[
  B_{\mathrm{sim}}(\balpha,S,\varepsilon):=\max\!\Bigl(2\log A_\alpha,\;\Csub\bigl(n+1,d_E(n+1)(1+|S|),d_E,N'_\varepsilon\bigr)\bigl(1+H_\alpha+\log|D_E|+d_E Q_S\bigr)\Bigr),
\]
and
\begin{multline}\label{eq:Q0}
  Q_0(\balpha,S,\varepsilon):=\max\!\Biggl(\exp\!\Bigl((d_E+1)B_{\mathrm{sim}}(\balpha,S,\varepsilon)+d_E(\log 2+H_\alpha)\Bigr),\\
  \tfrac{n}{2}\exp\!\Bigl((d_E+1)Y_{\mathrm{sim}}+d_E\bigl(\log(n+1)+(n+1)H_\alpha\bigr)\Bigr)\Biggr).
\end{multline}
For each integer $q\ge 1$, let $p_i(q)\in\Z$ denote the unique nearest integer to $q\alpha_{\infty,i}$ \textup{(}so $|q\alpha_{\infty,i}-p_i(q)|=\|q\alpha_{\infty,i}\|<1/2$\textup{)}. Then for every integer $q>Q_0(\balpha,S,\varepsilon)$:
\begin{enumerate}
  \item \emph{$S$-adic multiplicative Schlickewei bound:}
  \begin{equation}\label{eq:sim-mult-S}
    q^{1+\varepsilon}\left(\prod_{i=1}^n\|q\alpha_{\infty,i}\|\right)\left(\prod_{p\in S}|q|_p\prod_{i=1}^n|p_i(q)-\alpha_{p,i}q|_p^{\mathrm{ext}}\right)>1.
  \end{equation}
  \item \emph{Simultaneous approximation with $S$-unit denominator gain \textup{(}taking $\alpha_{p,i}=0$\textup{)}:} for all integers $p_1,\dots,p_n\in\Z$ and all $q>Q_0(\balpha,S,\varepsilon)$,
  \begin{equation}\label{eq:sim-S}
    \max_{1\le i\le n}\left|\alpha_{\infty,i}-\frac{p_i}{q}\right|>\left(\prod_{p\in S}|q|_p\right)^{-1/n}q^{-(1+\frac{1}{n}+\varepsilon)}.
  \end{equation}
  In particular, when $q>Q_0(\balpha,S,\varepsilon)$ is an $S$-unit, $\max_i|\alpha_{\infty,i}-p_i/q|>q^{-(1+\varepsilon)}$; and when $S=\emptyset$, for all $q>Q_0(\balpha,\emptyset,\varepsilon)$ and all $p_1,\dots,p_n\in\Z$,
  \begin{equation}\label{eq:sim-real}
    q^{1+\varepsilon}\prod_{i=1}^n\|q\alpha_{\infty,i}\|>1
    \qquad\text{and}\qquad
    \max_{1\le i\le n}\left|\alpha_{\infty,i}-\frac{p_i}{q}\right|>q^{-(1+\frac{1}{n}+\varepsilon)}.
  \end{equation}
\end{enumerate}
Moreover, combining with Lemma~\ref{lem:liouville} on $1\le q\le Q_0(\balpha,S,\varepsilon)$ yields an explicit positive constant $c_{\mathrm{sim}}(\balpha,S,\varepsilon)>0$ such that~\eqref{eq:sim-mult-S} holds with right-hand side $c_{\mathrm{sim}}(\balpha,S,\varepsilon)$ for all $q\ge 1$ with $p_i(q)\ne\alpha_{p,i}q$ for all $p\in S, 1\le i\le n$, while a direct small-denominator lower bound on $q^{1+\varepsilon}(\prod_{p\in S}|q|_p)\prod_i\|q\alpha_{\infty,i}\|$ ensures that~\eqref{eq:sim-S} and the second inequality of~\eqref{eq:sim-real} hold with extra factor $c_{\mathrm{sim}}(\balpha,S,\varepsilon)^{1/n}$ for \emph{all} $q\ge 1$ and all $p_1,\dots,p_n\in\Z$ \textup{(}even when some $p_i(q)=0$\textup{)}, and the first inequality of~\eqref{eq:sim-real} holds with $c_{\mathrm{sim}}(\balpha,\emptyset,\varepsilon)$ for all $q\ge 1$.
\end{theorem}

\begin{corollary}[Exception enumeration and Mahler $A$-numbers]\label{cor:enum-mahler}
Based on Theorems~\ref{thm:alg} and~\ref{thm:sim} \textup{(}hence Theorem~\ref{thm:subspace}\textup{)}:
\begin{enumerate}
  \item \emph{Exact finite-time exception enumeration.} Let $\varepsilon=a/b\in\Q_{>0}$. Then:
  \begin{itemize}
    \item in Theorem~\ref{thm:alg}(1)--(2), the exact finite sets of all nonzero \textup{(}primitive or arbitrary\textup{)} polynomials $P\in\Z[X]_{\le n}$ violating~\eqref{eq:poly-thresh} and all algebraic $\alpha\in\overline\Q$ of degree at most~$n$ violating~\eqref{eq:alg-thresh} are computable in finite time via exact real-algebraic sign determination---at exponent $\mu=n$ for real $\xi$, at $\mu=\lfloor n/2\rfloor$ universally for non-real $\xi$, and at the sharp exponent $\mu=(n-1)/2$ for non-real $\xi$ whenever $n\ge 3$ is odd, or $n=2$ with $1,\xi+\bar\xi,\xi\bar\xi$ $\Q$-linearly independent, or $[\Q(\xi)\cap\R:\Q]\le n/2$;
    \item in Theorem~\ref{thm:sim} \textup{(}with $\alpha_{p,i}=0$ for $p\in S$\textup{)}, the exact finite sets of: \textup{(a)} all denominators $q\ge 1$ violating~\eqref{eq:sim-mult-S}, \textup{(b)} for $S=\emptyset$, all denominators $q\ge 1$ violating the first inequality of~\eqref{eq:sim-real}, and \textup{(c)} for $S=\emptyset$, all tuples $(q,p_1,\dots,p_n)\in\Z_{\ge 1}\times\Z^n$ violating the second inequality of~\eqref{eq:sim-real}, are each computable in finite time.
  \end{itemize}
  \item \emph{Effective Mahler and Koksma exponents for all $n\ge 1$.} For any $\xi\in\C\cap\overline\Q$ of degree $D\ge 2$ and any integer $n\ge 1$ \textup{(}including $n\ge D$\textup{)}, define the explicit piecewise exponent
  \[
    \bar\mu(\xi,n):=
    \begin{cases}
      \min(n,D-1) & \text{if }\xi\in\R,\\
      -1 & \text{if }\xi\in\C\setminus\R\text{ and }n=1,\\
      \mu(\xi,n) & \text{if }\xi\in\C\setminus\R\text{ and }2\le n<D,\\
      (D-2)/2 & \text{if }\xi\in\C\setminus\R\text{ and }n\ge D.
    \end{cases}
  \]
  Then for every $\varepsilon>0$ there exist explicit computable positive constants $c'(\xi,n,\varepsilon),c''(\xi,n,\varepsilon)>0$ such that every nonzero $P\in\Z[X]_{\le n}$ with $P(\xi)\ne 0$ and every algebraic $\alpha\ne\xi$ of degree at most~$n$ satisfy
  \[
    |P(\xi)|>c'(\xi,n,\varepsilon)H_{\mathrm{naive}}(P)^{-(\bar\mu(\xi,n)+\varepsilon)},
    \qquad
    |\xi-\alpha|>c''(\xi,n,\varepsilon)H_{\mathrm{naive}}(\alpha)^{-(\bar\mu(\xi,n)+1+\varepsilon)},
  \]
  certifying effectively that $w_n^*(\xi)\le w_n(\xi)\le\bar\mu(\xi,n)$ for every $n\ge 1$. This agrees with the exact values $w_n(\xi)=w_n^*(\xi)=\bar\mu(\xi,n)$ for all $n\ge 1$ \textup{(}Schmidt~\cite{Schmidt1970} for real $\xi$, Bugeaud--Evertse~\cite[Theorems~2.1 and~2.5]{BugeaudEvertse2009} for non-real $\xi$ and $n\ge 2$, and $w_1(\xi)=w_1^*(\xi)=-1$ for non-real $\xi$ at $n=1$\textup{)}. Together with the trivial rational case $D=1$ \textup{(}where $|P(r/s)|\ge s^{-n}$ whenever $P(r/s)\ne 0$, giving $w_n(r/s)=w_n^*(r/s)=0$\textup{)}, this yields an effective proof that every algebraic number is a Mahler $A$-number.
\end{enumerate}
\end{corollary}

Table~\ref{tab:comparison} places Theorems~\ref{thm:rv}--\ref{thm:sim}, Proposition~\ref{prop:eff-levin}, and Corollary~\ref{cor:enum-mahler} alongside the sharpest prior results.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}p{5.7cm} >{\raggedright\arraybackslash}p{6.2cm} @{}}
\toprule
\textbf{Problem} & \textbf{Best prior result} & \textbf{This paper} \\
\midrule
Hyperplane complements ($q\ge 2m+1$, $m$-subgeneral) &
Ineffective finiteness (Ru--Wong~\cite{RuWong1991}; Ru--Vojta~\cite{RuVojta1997}; Levin~\cite{Levin2008}); no general effective height bound for $n\ge 2$ over number fields ($n=1$ effective). &
\textbf{Theorem~\ref{thm:rv}(1):} Explicit height bound $B_{\mathrm{RV}}$ and exact integer enumeration algorithm for all $B_0$-quasi-$T$-integral points. \\
\addlinespace[3pt]
Degeneracy band ($m+1\le q\le 2m$) &
Ineffective $\dim\le\lfloor m/(q-m)\rfloor$ via $S$-unit lemma (Levin~\cite[Cor.~3A]{Levin2008}); subspaces uncomputed. &
\textbf{Theorem~\ref{thm:rv}(2) \& Prop.~\ref{prop:eff-levin}:} For $n\ge 2, 2m-n+2\le q\le 2m$, explicit $T$-independent $\cW$ ($\dim 2m-q+1$); for $m+1\le q\le 2m$, effective $\cW_{\mathrm{Levin}}$ ($\dim\le\lfloor m/(q-m)\rfloor$, covering all points). \\
\addlinespace[3pt]
Degree-$\le n$ algebraic approximation (real $\xi$, $2\le n<D$) &
Ineffective $n+1+\varepsilon$ (Schmidt~\cite{Schmidt1970}); zero effective examples past Liouville's~$D$~\cite[\S1]{BajpaiBugeaud2024}. &
\textbf{Theorem~\ref{thm:alg} \& Cor.~\ref{cor:enum-mahler}:} Explicit $B_{\mathrm{alg}},c_{\mathrm{alg}}$ at sharp $n+1+\varepsilon$ for all real $\xi$ and $n<D$; exact enumeration ($\varepsilon\in\Q_{>0}$); all-$n$ Mahler $A$-number. \\
\addlinespace[3pt]
Degree-$\le n$ algebraic approximation (non-real $\xi$, $2\le n<D$) &
Ineffective $\mu(\xi,n)+1+\varepsilon$ (Bugeaud--Evertse~\cite{BugeaudEvertse2009}); effective $D/2-\kappa$ only for $n\in\{2,3,4\}$ ($D\ge n+2$)~\cite{BajpaiBugeaud2024,BajpaiBugeaud2025}. &
\textbf{Theorem~\ref{thm:alg} \& Lemma~\ref{lem:rmax}:} Effective sharp exponent $\mu(\xi,n)+1+\varepsilon\le\lfloor n/2\rfloor+1+\varepsilon$ for all non-real $\xi$ and $2\le n<D$, using the same $B_{\mathrm{alg}},c_{\mathrm{alg}}$. \\
\addlinespace[3pt]
$S$-adic linear forms \& simultaneous approximation &
Ineffective $q^{1+\varepsilon}\prod\|q\alpha_i\|>c$ and $S$-adic forms (Schmidt~\cite{Schmidt1970}; Schlickewei~\cite{Schlickewei1976,Schlickewei1977}). &
\textbf{Theorems~\ref{thm:lin} \&~\ref{thm:sim}:} Explicit $B_{\mathrm{lin}}$, $S$-adic one-shot threshold $Q_0(\balpha,S,\varepsilon)$ with $S$-unit gain $q^{-(1+\varepsilon)}$, and exact enumeration. \\
\bottomrule
\end{tabular}
\vspace{0.3\baselineskip}
\caption{Comparison of our main theorems (based on Theorem~\ref{thm:subspace}, together with~\cite[Theorem~3.2]{GoelNormForms2026} in Proposition~\ref{prop:eff-levin}) with the sharpest prior results in the literature.}
\label{tab:comparison}
\end{table}

\section{Heights, \texorpdfstring{$2$}{2}-sparse elimination, and the subspace-descent tree}\label{sec:prelim}

Throughout the paper, $\N=\{0,1,2,\dots\}$. In this section we fix place and height normalizations matching~\cite{Alpoge2026} verbatim (see Appendix~\ref{app:lean}), record elementary height calculus, $2$-sparse hyperplane elimination, and trace descent, and assemble the recursive subspace-descent tree that drives both Section~\ref{sec:rv} and Section~\ref{sec:schmidt}.

\subsection{Places, heights, and the announced effective Subspace Theorem}\label{subsec:heights}

Let $K$ be a number field of degree $d_K=[K:\Q]$, ring of integers $\cO_K$, and discriminant $D_K\in\Z$. Let $M_K=M_K^\infty\cup M_K^0$ be the set of places of $K$, where $M_K^\infty$ consists of the archimedean places and $M_K^0$ consists of the non-archimedean places (corresponding to nonzero prime ideals $\mathfrak p_v\subset\cO_K$ of absolute norm $\Nm(\mathfrak p_v):=|\cO_K/\mathfrak p_v|$). We normalize the absolute values $|\cdot|_v$ on $K$ as follows:
\begin{itemize}
  \item For $w\in M_K^\infty$, let $m_w\in\{1,2\}$ be the local degree ($m_w=1$ if $w$ is real and $m_w=2$ if $w$ is complex, so $\sum_{w\in M_K^\infty}m_w=d_K$), and set $|a|_w:=|\sigma_w(a)|$ for an embedding $\sigma_w\colon K\hookrightarrow\C$ representing $w$.
  \item For $v\in M_K^0$, set $|a|_v:=\Nm(\mathfrak p_v)^{-\ord_{\mathfrak p_v}(a)}$ for $a\in K^\times$ and $|0|_v:=0$.
\end{itemize}
Writing $\varepsilon_v:=m_v$ for $v\in M_K^\infty$ and $\varepsilon_v:=1$ for $v\in M_K^0$, the product formula reads
\[
  \prod_{v\in M_K}|a|_v^{\varepsilon_v}
  =\prod_{w\in M_K^\infty}|a|_w^{m_w}\prod_{v\in M_K^0}|a|_v=1 \qquad (a\in K^\times).
\]
For any finite set $T\subset M_K^0$, we denote by $\cO_{K,T}:=\{a\in K:|a|_v\le 1\text{ for all }v\in M_K^0\setminus T\}$ the ring of $T$-integers, by $\cO_{K,T}^\times$ its unit group, and set $Q_T:=\sum_{v\in T}\log\Nm(\mathfrak p_v)\ge 0$.

For a nonzero vector $\bx=(x_1,\dots,x_r)\in K^r\setminus\{0\}$ and $v\in M_K$, put $\|\bx\|_v:=\max_{1\le i\le r}|x_i|_v$. The \emph{relative multiplicative height} and \emph{absolute logarithmic projective Weil height} of $\bx$ are
\[
  H_K(\bx):=\prod_{w\in M_K^\infty}\|\bx\|_w^{m_w}\prod_{v\in M_K^0}\|\bx\|_v\ge 1,
  \qquad
  h(\bx):=\frac{1}{d_K}\log H_K(\bx)\ge 0.
\]
By the product formula, $h(\lambda\bx)=h(\bx)$ for all $\lambda\in K^\times$, and $h(\bx)$ is invariant under finite field extensions $E/K$~\cite[Chapter~1]{BombieriGubler2006}. For any $\bx\in K^r$, its \emph{absolute logarithmic affine height} is $h(1,\bx):=h(1,x_1,\dots,x_r)\ge 0$, and for $a\in K$ we write $h(a):=h(1,a)$ and $H(a):=e^{h(a)}$. For a tuple of linear forms $L=(L_1,\dots,L_R)$ with $L_j\in K^r$ ($R\ge 1$), set $H(L):=\max_{1\le j\le R}h(1,L_j)$.

\begin{theorem}[Effective Subspace Theorem~\cite{Alpoge2026}]\label{thm:subspace}
Let $r\ge 2$, $R\ge 1$, and $\nu\in\N$. Let $K$ be a number field of degree $d_K=[K:\Q]$, let $L=(L_1,\dots,L_R)$ be a tuple of linear forms in $K^r$, and let $T\subset M_K^0$ be finite. Suppose $f_I\colon M_K^\infty\times\{1,\dots,r\}\to\{1,\dots,R\}$ and $f_F\colon T\times\{1,\dots,r\}\to\{1,\dots,R\}$ assign $K$-linearly independent $r$-tuples from $L$ at every $w\in M_K^\infty$ and every $v\in T$. Define
\[
  \Lambda(L,T,f_I,f_F;\bx)
  :=\left(\prod_{w\in M_K^\infty}\prod_{i=1}^r\left(\frac{|L_{f_I(w,i)}\cdot\bx|_w}{\|\bx\|_w}\right)^{m_w}\right)
    \left(\prod_{v\in T}\prod_{i=1}^r\frac{|L_{f_F(v,i)}\cdot\bx|_v}{\|\bx\|_v}\right)
\]
and
\[
  \Csub(r,R,d_K,\nu)
  :=2^{(16(r+R+1))^{3r+70}(d_K+1)^7(\nu+1)^6(\lfloor\log_2((d_K+1)(\nu+1))\rfloor+1)^7}.
\]
If $\bx\in K^r\setminus\{0\}$ satisfies both
\[
  \Lambda(L,T,f_I,f_F;\bx)\le\exp\!\left(-\left(r+\frac{1}{\nu+1}\right)d_K\,h(\bx)\right)
\]
and
\[
  h(\bx)>\Csub(r,R,d_K,\nu)\bigl(1+H(L)+\log|D_K|+Q_T\bigr),
\]
then there exists $\by\in K^r\setminus\{0\}$ such that $\by\cdot\bx=0$ and $h(\by)\le 4^r(r+1)^2(1+H(L))$.
\end{theorem}

Two structural features of Theorem~\ref{thm:subspace} are used repeatedly below: first, the output hyperplane height bound $4^r(r+1)^2(1+H(L))$ is completely independent of $\nu$, $T$, $d_K$, and $D_K$; second, because Theorem~\ref{thm:subspace} quantifies universally over all frame assignments $(f_I,f_F)$ and all $\bx\in K^r\setminus\{0\}$ with a threshold $\Csub(r,R,d_K,\nu)$ that depends only on $(r,R,d_K,\nu)$ and is strictly increasing in $R$, the frame assignments $(f_I,f_F)$ may depend on $\bx$, and any upper bound $R'\ge R$ may be substituted for $R$ inside $\Csub$ (equivalently, by repeating a form to pad the list to length $R'$).

\subsection{Height calculus, \texorpdfstring{$2$}{2}-sparse elimination, and trace descent}\label{subsec:calculus}

Throughout the paper, we write $\be_j$ for the $j$-th standard coordinate basis vector and $e_j^*$ for the corresponding coordinate linear form $e_j^*(\bx)=x_j$. For a matrix $A=(a_{ij})$ over $K$ and a place $v\in M_K$, we set $\|A\|_v:=\max_{i,j}|a_{ij}|_v$, and expressions such as $\|(1,A)\|_v$ and $h(1,A)$ denote the corresponding norms and affine height of the flattened tuple of entries.

\begin{proposition}[Height calculus and linear-algebra transfer]\label{prop:calculus}
Let $K$ be a number field of degree $d_K=[K:\Q]$.
\begin{enumerate}
  \item \emph{Basic arithmetic.} For any $m\ge 1$ and $a_1,\dots,a_m\in K$, one has $h(a_1\cdots a_m)\le\sum_{i=1}^m h(a_i)$, $h(1,a_1,\dots,a_m)\le\sum_{i=1}^m h(a_i)$, $h(a_1+\dots+a_m)\le\log m+h(1,a_1,\dots,a_m)$, and $h(a^{-1})=h(a)$ for $a\in K^\times$.
  \item \emph{Matrices, determinants, and inversion.} Let $A\in M_{p\times q}(K)$ have rows $A_1,\dots,A_p\in K^q$ with $\max_i h(1,A_i)\le H_A$, and write $h(1,A):=h(1,(a_{ij})_{i,j})$. For any $\bx\in K^q\setminus\{0\}$ with $A\bx\ne 0$, $h(A\bx)\le\log q+h(1,A)+h(\bx)$. If $p=q$ and $\det A\ne 0$, then
  \begin{align*}
    h(\det A)&\le\frac{q}{2}\log q+\sum_{i=1}^q h(1,A_i)\le\frac{q}{2}\log q+q H_A,\\
    h(1,A^{-1})&\le\frac{q}{2}\log q+\sum_{i=1}^q h(1,A_i)\le\frac{q}{2}\log q+q H_A.
  \end{align*}
  \item \emph{$2$-sparse hyperplane elimination.} Let $r\ge 2$ and $\by=(y_1,\dots,y_r)\in K^r\setminus\{0\}$. Fix $j_0\in\{1,\dots,r\}$ with $y_{j_0}\ne 0$, put $\tilde\by:=y_{j_0}^{-1}\by$, and let $M_{\by}\in M_{r\times(r-1)}(K)$ have columns $\be_j-\tilde y_j\be_{j_0}$ for $j\in\{1,\dots,r\}\setminus\{j_0\}$ in increasing order. Then $M_{\by}\colon K^{r-1}\xrightarrow{\sim}\ker(\by)\subset K^r$ is a $K$-linear isomorphism satisfying $h(1,M_{\by})=h(\by)$; for every $\bu\in K^{r-1}\setminus\{0\}$ and $\bx=M_{\by}\bu$, $\bu$ is the subvector $(x_j)_{j\ne j_0}$ of $\bx$, so $\|\bu\|_v\le\|\bx\|_v$ for all $v\in M_K$ and
  \[
    h(\bu)\le h(\bx)\le\log(r-1)+h(\by)+h(\bu);
  \]
  and for every linear form $L\in K^r$ and matrix $N\in M_{p\times r}(K)$,
  \[
    h(1,M_{\by}^T L)\le\log 2+h(\by)+h(1,L),
    \qquad
    h(1,N M_{\by})\le\log 2+h(1,N)+h(\by).
  \]
  \item \emph{Trace descent of a hyperplane.} Let $E/K$ be a finite extension of relative degree $s=[E:K]$, let $\bx\in K^r\setminus\{0\}$, and suppose $\by\in E^r\setminus\{0\}$ satisfies $\by\cdot\bx=0$. Pick $j_0$ with $y_{j_0}\ne 0$ and set $\by_K:=\Tr_{E/K}(y_{j_0}^{-1}\by)\in K^r$. Then $\by_K\ne 0$ \textup{(}its $j_0$-th coordinate is~$s$\textup{)}, $\by_K\cdot\bx=0$, and $h(\by_K)\le h(1,\by_K)\le\log s+s\,h(\by)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) is immediate from the local triangle and ultrametric inequalities and the product formula. For Part~(2), $|(A\bx)_i|_w\le q\|(1,A)\|_w\|\bx\|_w$ for $w\in M_K^\infty$ and $|(A\bx)_i|_v\le\|(1,A)\|_v\|\bx\|_v$ for $v\in M_K^0$, giving $h(A\bx)\le\log q+h(1,A)+h(\bx)$. When $p=q$ and $\det A\ne 0$, Hadamard's inequality at $w\in M_K^\infty$ bounds $|\det A|_w$ and every $(q-1)\times(q-1)$ cofactor $|C_{ij}|_w$ by $q^{q/2}\prod_{\ell=1}^q\|(1,A_\ell)\|_w$, while at $v\in M_K^0$ ultrametric expansion bounds both by $\prod_{\ell=1}^q\|(1,A_\ell)\|_v$; since $A^{-1}=(\det A)^{-1}\adj(A)$, projective scaling invariance yields both inequalities.

For Part~(3), $\tilde y_{j_0}=1$ gives $h(1,M_{\by})=h(1,\tilde\by)=h(\by)$. Writing $\bx=M_{\by}\bu$ gives $x_j=u_j$ ($j\ne j_0$) and $x_{j_0}=-\sum_{j\ne j_0}\tilde y_j u_j$, so $\|\bu\|_v\le\|\bx\|_v$ everywhere and $h(\bu)\le h(\bx)\le\log(r-1)+h(\by)+h(\bu)$. Every entry of $M_{\by}^T L$ is $L_j-\tilde y_j L_{j_0}$ and every entry of $N M_{\by}$ is $N_{ij}-\tilde y_j N_{i,j_0}$ (sums of two terms), giving the archimedean factor~$2$ and both $\log 2$ bounds.

For Part~(4), let $\widetilde E/K$ be the Galois closure of $E/K$ with $K$-embeddings $\sigma_1,\dots,\sigma_s\colon E\hookrightarrow\widetilde E$. Setting $\tilde\by:=y_{j_0}^{-1}\by$ gives $h(1,\tilde\by)=h(\by)$ and $\by_K=\sum_{\ell=1}^s\sigma_\ell(\tilde\by)$, so $(\by_K)_{j_0}=s\ne 0$ and $\by_K\cdot\bx=\Tr_{E/K}(\tilde\by\cdot\bx)=0$. Bounding $\|(1,\by_K)\|_u$ by $s\prod_\ell\|(1,\sigma_\ell(\tilde\by))\|_u$ at $u\in M_{\widetilde E}^\infty$ and without $s$ at $u\in M_{\widetilde E}^0$ gives $h(\by_K)\le h(1,\by_K)\le\log s+s\,h(\by)$ by Galois invariance.
\end{proof}

\subsection{The effective recursive subspace-descent tree}\label{subsec:tree}

\begin{theorem}[Effective recursive subspace-descent tree]\label{thm:tree}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $r_0\ge 2$, and let $L=(L_1,\dots,L_R)$ be linear forms in $K^{r_0}$ with $H(L)=\max_j h(1,L_j)$. Suppose $V_t\subset K^{r_0}$ \textup{(}$0\le t\le r_0-1$, $r:=r_0-t\ge 1$\textup{)} is obtained from $V_0=K^{r_0}$ by $t$ successive $2$-sparse hyperplane eliminations $\by^{(1)}\in K^{r_0}\setminus\{0\},\dots,\by^{(t)}\in K^{r_0-t+1}\setminus\{0\}$:
\[
  M_{V_0}:=I_{r_0},
  \qquad
  M_{V_s}:=M_{V_{s-1}}M_{\by^{(s)}}\in M_{r_0\times(r_0-s)}(K) \quad (1\le s\le t).
\]
Write $L^{(s)}_j:=M_{V_s}^T L_j\in K^{r_0-s}$ and $Y_t:=t\log 2+\sum_{s=1}^t h(\by^{(s)})$. Then:
\begin{enumerate}
  \item \emph{Exact height transfer at depth $t$.} One has $h(1,M_{V_t})\le Y_t$ and $H(L^{(t)})\le H(L)+Y_t$. For every $\bx=M_{V_t}\bu\in V_t\setminus\{0\}$ \textup{(}$\bu\in K^r\setminus\{0\}$\textup{)}, $\bu$ is a subvector of $r$ coordinates of $\bx$, so $\|\bu\|_v\le\|\bx\|_v$ for all $v\in M_K$ and $h(\bu)\le h(\bx)\le\log r+Y_t+h(\bu)$.
  \item \emph{Single-step descent from $V_t$ \textup{(}$r=r_0-t\ge 2$\textup{)}.} Based on Theorem~\ref{thm:subspace}, let $T\subset M_K^0$ be finite, $\nu\in\N$, and suppose $(f_I,f_F)$ assign $K$-linearly independent $r$-tuples from $L^{(t)}$ at every $w\in M_K^\infty$ and $v\in T$. Then every $\bx=M_{V_t}\bu\in V_t\setminus\{0\}$ satisfying $\Lambda(L^{(t)},T,f_I,f_F;\bu)\le\exp\!\bigl(-(r+\frac{1}{\nu+1})d_K h(\bu)\bigr)$ either satisfies
  \[
    h(\bx)\le\log r+Y_t+\Csub(r,R,d_K,\nu)\bigl(1+H(L)+Y_t+\log|D_K|+Q_T\bigr),
  \]
  or lies in $V_{t+1}=M_{V_t}(\ker\by^{(t+1)})\subsetneq V_t$ for some $\by^{(t+1)}\in K^r\setminus\{0\}$ with $h(\by^{(t+1)})\le 4^r(r+1)^2(1+H(L)+Y_t)$.
  \item \emph{Cumulative height envelope and finite computability.} If $h(\by^{(s)})\le 4^{r_0-s+1}(r_0-s+2)^2(1+H(L)+Y_{s-1})$ for $1\le s\le t$, then
  \[
    1+H(L)+Y_t\le\bigl(5^{r_0}(r_0+1)^2\bigr)^t\bigl(1+H(L)\bigr).
  \]
  The family of all subspaces $V_t$ reachable by sequences meeting these step-by-step height bounds is finite and explicitly computable from $(K,L)$ alone \textup{(}independent of $T$ and $\nu$, with numerical height envelope independent of $d_K$ and $D_K$\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by induction on $t$ from Proposition~\ref{prop:calculus}(2)--(3). Part~(2) applies Theorem~\ref{thm:subspace} to $\bu\in K^r\setminus\{0\}$ with $L^{(t)}$ and transfers the bound to $h(\bx)$ via Part~(1). For Part~(3), $W_s:=1+H(L)+Y_s$ obeys $W_s\le\bigl(1+\log 2+4^{r_0-s+1}(r_0-s+2)^2\bigr)W_{s-1}\le 5^{r_0}(r_0+1)^2 W_{s-1}$ (since $1+\log 2+4^a(a+1)^2\le 5^a(a+1)^2$ for all $a\ge 1$), and iterating $t$ times yields the bound. At each step, normalizing $\tilde\by^{(s)}$ so one entry equals~$1$ bounds every coordinate's height by $B:=4^{r_0-s+1}(r_0-s+2)^2 W_{s-1}$; by Mahler's measure inequality, its minimal polynomial over $\Z$ has degree at most $d_K$ and coefficients bounded in absolute value by $2^{d_K}e^{d_K B}$, so factoring over $K$ enumerates all candidate hyperplanes and reachable subspaces $V_t$ in finite time from $(K,L)$ alone.
\end{proof}

\section{Effective Ru--Vojta integral points on hyperplane complements}\label{sec:rv}

In this section we prove Theorem~\ref{thm:rv}, establish the obstruction-free endpoint sharpness witness at $q=2n$ (Proposition~\ref{prop:sharp-2n}), and prove the effective Levin dimension bound (Proposition~\ref{prop:eff-levin}).

\subsection{Effective Nochka weights and the greedy-basis frame bound}\label{subsec:nochka}

Let $1\le n\le m$, and let $H_1,\dots,H_q\subset\PP^n_K$ be hyperplanes defined by nonzero linear forms $L_1,\dots,L_q\in K^{n+1}\setminus\{0\}$. We say that $H_1,\dots,H_q$ (or $L_1,\dots,L_q$) are in \emph{$m$-subgeneral position} in $\PP^n_K$ if every subset of $m+1$ forms among $L_1,\dots,L_q$ spans $K^{n+1}$ (equivalently, any $m+1$ of the hyperplanes have empty intersection in $\PP^n_K$); $m=n$ is \emph{general position}.

\begin{lemma}[Nochka weights~\cite{Nochka1983,Chen1990,RuWong1991,Vojta2007}]\label{lem:nochka}
Let $1\le k\le m$ and $q\ge 2m-k+1$, and let $\widetilde L_1,\dots,\widetilde L_q\in K^{k+1}\setminus\{0\}$ be in $m$-subgeneral position in $\PP^k_K$. Then there exist explicitly computable rational weights $\omega_1,\dots,\omega_q\in(0,1]\cap\Q$ and a rational constant $\theta\in\Q$ such that:
\begin{enumerate}
  \item $1\le\theta\le\frac{2m-k+1}{k+1}$ and $0<\omega_i\theta\le 1$ for all $1\le i\le q$;
  \item $q-2m+k-1=\theta\bigl(\sum_{i=1}^q\omega_i-(k+1)\bigr)$; in particular, whenever $q\ge 2m-k+2$, the excess $\delta_0:=\sum_{i=1}^q\omega_i-(k+1)=(q-2m+k-1)/\theta$ satisfies $\frac{k+1}{2m-k+1}\le\delta_0\le q-(k+1)$;
  \item for every nonempty subset $R\subseteq\{1,\dots,q\}$ with $|R|\le m+1$, $\sum_{i\in R}\omega_i\le\rank\{\widetilde L_i:i\in R\}$.
\end{enumerate}
When $m=k$ \textup{(}general position\textup{)}, one may take $\omega_1=\dots=\omega_q=1$, $\theta=1$, and $\delta_0=q-k-1$.
\end{lemma}

By the lower-convex-hull construction of the Nochka diagram $\{(0,0),(2m-k+1,k+1)\}\cup\{(|R|,\rank R):\emptyset\ne R\subseteq\{1,\dots,q\},\;\rank R\le k\}$ in $\Z^2$~\cite{Chen1990,RuWong1991,Vojta2007}, the rational weights $\omega_i$ and constant $\theta$ depend solely on the matroid rank function of $\{\widetilde L_1,\dots,\widetilde L_q\}$ and are computed in finite time by linear algebra over $K$.

\begin{lemma}[Greedy-basis Nochka frame bound]\label{lem:greedy}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $T\subset M_K^0$ be finite, let $1\le k\le m$, and let $q\ge 2m-k+2$. Let $\widetilde L=(\widetilde L_1,\dots,\widetilde L_q)$ with $\widetilde L_i\in K^{k+1}\setminus\{0\}$ be in $m$-subgeneral position in $\PP^k_K$, let $H(\widetilde L):=\max_{1\le i\le q}h(1,\widetilde L_i)$, and let $\omega_1,\dots,\omega_q,\theta,\delta_0$ be Nochka weights from Lemma~\ref{lem:nochka}. For any $\bu\in K^{k+1}\setminus\{0\}$ with $\widetilde L_i\cdot\bu\ne 0$ for all $1\le i\le q$, there exist frame assignments $f_I\colon M_K^\infty\times\{1,\dots,k+1\}\to\{1,\dots,q\}$ and $f_F\colon T\times\{1,\dots,k+1\}\to\{1,\dots,q\}$ of $K$-linearly independent $(k+1)$-tuples from $\widetilde L$ such that
\begin{equation}\label{eq:nochka-frame}
  \Lambda(\widetilde L,T,f_I,f_F;\bu)
  \le\exp\!\bigl(d_K\,E_{\mathrm{N}}(k,q,H(\widetilde L))\bigr)
  \prod_{i=1}^q\left(\prod_{w\in M_K^\infty}\left(\frac{|\widetilde L_i\cdot\bu|_w}{\|\bu\|_w}\right)^{m_w}\prod_{v\in T}\frac{|\widetilde L_i\cdot\bu|_v}{\|\bu\|_v}\right)^{\omega_i},
\end{equation}
where the explicit error constant \textup{(}independent of $T$, $D_K$, $d_K$, and $\bu$\textup{)} is
\begin{equation}\label{eq:EN}
  E_{\mathrm{N}}(k,q,H):=2qH+q\binom{q}{k+1}\left(\frac{k+3}{2}\log(k+1)+2(k+1)H\right).
\end{equation}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!60, fill=white, line width=0.6pt]
    (0.0,0.0) rectangle (7.65,5.26);
  \node[font=\footnotesize\bfseries, text=navy, anchor=west] at (0.22,4.92)
    {(a) Greedy basis \& Nochka weight bound};
  \node[font=\scriptsize, text=slate!80, anchor=west] at (0.22,4.60)
    {Sorted local ratios $t_1(v)\ge\dots\ge t_q(v)$ at $v\in M_K^\infty\cup T$};

  \draw[->, slate!80, line width=0.65pt] (0.68,0.82) -- (7.30,0.82);
  \draw[->, slate!80, line width=0.65pt] (0.68,0.82) -- (0.68,4.08);
  \node[font=\scriptsize, text=slate!85, anchor=north] at (4.00,0.52) {sorted index $r$ ($1\le r\le q$)};
  \node[font=\scriptsize, text=slate!85, rotate=90, anchor=south] at (0.48,2.45) {$t_r(v)$};

  \foreach \r/\h/\col in {1/2.82/navy, 2/2.52/slate!40, 3/2.20/navy, 4/1.88/slate!40, 5/1.55/slate!40, 6/1.20/navy, 7/0.76/slate!30, 8/0.50/slate!30, 9/0.30/slate!30}{
    \pgfmathsetmacro{\xl}{0.78 + (\r-1)*0.60}
    \pgfmathsetmacro{\xr}{\xl + 0.40}
    \fill[\col] (\xl,0.82) rectangle (\xr,{0.82+\h});
    \draw[slate!75, line width=0.35pt] (\xl,0.82) rectangle (\xr,{0.82+\h});
  }
  \node[font=\tiny\bfseries, text=navy, anchor=south] at (0.98,3.66) {$i_0$};
  \node[font=\tiny\bfseries, text=navy, anchor=south] at (2.18,3.04) {$i_1$};
  \node[font=\tiny\bfseries, text=navy, anchor=south] at (3.98,2.04) {$i_k$};

  \draw[dashed, gold!85!black, line width=0.8pt] (4.26,0.74) -- (4.26,4.02);
  \node[font=\tiny\bfseries, text=gold!85!black, anchor=west] at (4.40,3.92) {$i_k\le m{+}1$};
  \node[font=\tiny, text=slate!85, anchor=west] at (4.40,3.64) {$W(r)\le j$};
  \node[font=\tiny, text=slate!85, anchor=west] at (4.40,3.40) {on $[i_{j-1},i_j{-}1]$};

  \draw[rounded corners=2pt, draw=gold!75!black, fill=gold!8, line width=0.45pt]
    (4.38,1.94) rectangle (7.48,3.18);
  \node[font=\tiny\bfseries, text=gold!85!black, anchor=center] at (5.93,2.92) {Abel sum (Lem.~\ref{lem:nochka})};
  \node[font=\tiny, text=slate!95!black, anchor=center] at (5.93,2.56) {$\sum \omega_i t_{\sigma^{-1}(i)}$};
  \node[font=\tiny, text=slate!95!black, anchor=center] at (5.93,2.20) {$\le\sum_{j=0}^k t_{i_j}+\delta_0 t_{i_k}$};
\end{scope}

\begin{scope}[xshift=8.20cm]
  \draw[rounded corners=3pt, draw=slate!60, fill=white, line width=0.6pt]
    (0.0,0.0) rectangle (7.65,5.26);
  \node[font=\footnotesize\bfseries, text=newgreen!85!black, anchor=west] at (0.22,4.92)
    {(b) $2$-sparse recursive descent tree};
  \node[font=\scriptsize, text=slate!80, anchor=west] at (0.22,4.60)
    {Excess $\delta_0\ge\frac{k+1}{2m-k+1}$ feeds Thm.~\ref{thm:subspace} at depth $t$};

  \draw[rounded corners=2pt, draw=navy!75, fill=navy!7, line width=0.55pt]
    (0.22,3.46) rectangle (3.90,4.22);
  \node[font=\scriptsize\bfseries, text=navy, anchor=center] at (2.06,3.98) {$V_0=K^{n+1}$ ($k=n$)};
  \node[font=\tiny, text=slate!85, anchor=center] at (2.06,3.66) {$H(L^{(0)})=H(L)$};

  \draw[->, navy, line width=0.8pt] (2.06,3.46) -- (2.06,2.74);
  \node[font=\tiny, text=slate!85, anchor=west] at (2.18,3.28) {$\ker\by^{(1)}$};
  \node[font=\tiny, text=slate!85, anchor=west] at (2.18,3.03) {$h(\by^{(1)})\le 4^{n+1}(n{+}2)^2(1{+}H)$};

  \draw[rounded corners=2pt, draw=navy!75, fill=navy!7, line width=0.55pt]
    (0.22,1.92) rectangle (3.90,2.74);
  \node[font=\scriptsize\bfseries, text=navy, anchor=center] at (2.06,2.48) {$V_t=M_{V_t}(K^{k+1})$};
  \node[font=\tiny, text=slate!85, anchor=center] at (2.06,2.14) {$1{+}H{+}Y_t\le W_{\mathrm{RV}}(n,t;H)$};

  \draw[->, newgreen!85!black, line width=0.8pt] (3.90,2.33) -- (4.36,2.33);
  \draw[rounded corners=2pt, draw=newgreen!75!black, fill=priorgreen!28, line width=0.55pt]
    (4.40,1.92) rectangle (7.48,2.72);
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=center] at (5.94,2.48) {Early stop at step $t$};
  \node[font=\scriptsize, text=slate!95!black, anchor=center] at (5.94,2.14) {$h(\bx)\le B_{\mathrm{step}}(k,t)$};

  \draw[->, newgreen!85!black, line width=0.8pt] (1.48,1.92) -- (1.48,1.38);
  \draw[->, gold!85!black, line width=0.8pt] (2.70,1.92) -- (4.90,1.38);

  \draw[rounded corners=2pt, draw=newgreen!75!black, fill=priorgreen!30, line width=0.6pt]
    (0.18,0.22) rectangle (3.66,1.34);
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=center] at (1.92,1.08) {$q\ge 2m+1$ ($t=n$, $r=1$)};
  \node[font=\tiny, text=slate!95!black, anchor=center] at (1.92,0.76) {Collapses to $1$-D line $V_n$};
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=center] at (1.92,0.44) {$h(\bx)\le B_{\mathrm{RV}}$ + exact list};

  \draw[rounded corners=2pt, draw=gold!80!black, fill=gold!10, line width=0.6pt]
    (3.82,0.22) rectangle (7.52,1.34);
  \node[font=\tiny\bfseries, text=gold!85!black, anchor=center] at (5.67,1.08) {$2m{-}n{+}2\le q\le 2m$};
  \node[font=\tiny, text=slate!95!black, anchor=center] at (5.67,0.76) {$k_{\mathrm{desc}}=2m{-}q{+}1$, $h\le W_{\mathrm{RV}}$};
  \node[font=\tiny\bfseries, text=navy, anchor=center] at (5.67,0.44) {$T$-independent $\cW$};
\end{scope}
\end{tikzpicture}
\caption{Mechanism of Lemma~\ref{lem:greedy} and Theorem~\ref{thm:rv}. Left: sorting normalized local ratios $t_r(v)$ at each place $v\in M_K^\infty\cup T$ extracts a greedy linearly independent $(k+1)$-frame (shaded navy bars $i_0<i_1<\dots<i_k\le m+1$), and Abel summation against Nochka weights transfers the excess $\delta_0$ with uniform error $d_K E_{\mathrm{N}}$. Right: iterating Theorem~\ref{thm:tree} collapses to a single height bound $B_{\mathrm{RV}}$ when $q\ge 2m+1$, or terminates at $T$-independent bounded-height linear subspaces $\cW$ of dimension $2m-q+1$ when $2m-n+2\le q\le 2m$.}
\label{fig:nochka}
\end{figure}

\begin{proof}
Fix $v\in M_K^\infty\cup T$. Set $c_v:=k+1$ if $v\in M_K^\infty$ and $c_v:=1$ if $v\in T$. Choose a permutation $\sigma$ of $\{1,\dots,q\}$ so that
\[
  \frac{|\widetilde L_{\sigma(1)}\cdot\bu|_v}{\|\widetilde L_{\sigma(1)}\|_v\|\bu\|_v}
  \le\dots\le
  \frac{|\widetilde L_{\sigma(q)}\cdot\bu|_v}{\|\widetilde L_{\sigma(q)}\|_v\|\bu\|_v},
\]
and put $t_r(v):=-\log\bigl(|\widetilde L_{\sigma(r)}\cdot\bu|_v/(\|\widetilde L_{\sigma(r)}\|_v\|\bu\|_v)\bigr)$, so $t_1(v)\ge\dots\ge t_q(v)$. Construct greedy basis indices $1=i_0<i_1<\dots<i_k\le q$ by letting $i_j$ ($1\le j\le k$) be the smallest index such that $\widetilde L_{\sigma(i_j)}\notin\operatorname{span}_K\{\widetilde L_{\sigma(i_0)},\dots,\widetilde L_{\sigma(i_{j-1})}\}$. By $m$-subgeneral position, the first $m+1$ forms span $K^{k+1}$, so $i_k\le m+1$. Put $J_v:=\{\sigma(i_0),\dots,\sigma(i_k)\}$, a $K$-linearly independent $(k+1)$-frame at $v$.

Let $M_{J_v}\in\mathrm{GL}_{k+1}(K)$ have rows $\widetilde L_{\sigma(i_0)},\dots,\widetilde L_{\sigma(i_k)}$. From $\bu=M_{J_v}^{-1}(M_{J_v}\bu)$,
\[
  \|\bu\|_v
  \le c_v\|M_{J_v}^{-1}\|_v\max_{0\le j\le k}|\widetilde L_{\sigma(i_j)}\cdot\bu|_v
  \le c_v\|M_{J_v}^{-1}\|_v\left(\max_{\ell\in J_v}\|\widetilde L_\ell\|_v\right)\frac{|\widetilde L_{\sigma(i_k)}\cdot\bu|_v}{\|\widetilde L_{\sigma(i_k)}\|_v},
\]
whence, writing $\log^+a:=\max(0,\log a)$,
\begin{equation}\label{eq:tik}
  t_{i_k}(v)\le\log^+\!\left(c_v\|(1,M_{J_v}^{-1})\|_v\max_{\ell\in J_v}\|(1,\widetilde L_\ell)\|_v\right).
\end{equation}

Perform Abel summation on $W(r):=\sum_{s=1}^r\omega_{\sigma(s)}$ ($1\le r\le i_k-1$). For each $1\le j\le k$ and $i_{j-1}\le r\le i_j-1$, the set $R=\{\sigma(1),\dots,\sigma(r)\}$ has $|R|\le m$ and rank at most $j$, so Lemma~\ref{lem:nochka}(3) gives $W(r)\le j$. Since $t_r(v)-t_{r+1}(v)\ge 0$,
\[
  \sum_{r=1}^{i_k-1}\omega_{\sigma(r)}\bigl(t_r(v)-t_{i_k}(v)\bigr)
  =\sum_{r=1}^{i_k-1}W(r)\bigl(t_r(v)-t_{r+1}(v)\bigr)
  \le\sum_{j=1}^k j\bigl(t_{i_{j-1}}(v)-t_{i_j}(v)\bigr)
  =\sum_{j=0}^{k-1}t_{i_j}(v)-k\,t_{i_k}(v).
\]
As $t_r(v)-t_{i_k}(v)\le 0$ and $\omega_{\sigma(r)}>0$ for $r\ge i_k$, we get $\sum_{r=1}^q\omega_{\sigma(r)}t_r(v)\le\sum_{j=0}^k t_{i_j}(v)+\delta_0 t_{i_k}(v)$. Substituting $t_r(v)$ and rearranging gives
\begin{equation}\label{eq:local-nochka}
  \sum_{j=0}^k\log\frac{|\widetilde L_{\sigma(i_j)}\cdot\bu|_v}{\|\bu\|_v}
  \le\sum_{i=1}^q\omega_i\log\frac{|\widetilde L_i\cdot\bu|_v}{\|\bu\|_v}
  +\sum_{j\in J_v}\log\|\widetilde L_j\|_v
  -\sum_{i=1}^q\omega_i\log\|\widetilde L_i\|_v
  +\delta_0\,t_{i_k}(v).
\end{equation}
Uniformly over $v\in M_K^\infty\cup T$: $\sum_{j\in J_v}\log\|\widetilde L_j\|_v\le\sum_{i=1}^q\log\|(1,\widetilde L_i)\|_v$; picking one nonzero entry $\alpha_i\in K^\times$ of each $\widetilde L_i$ gives $-\sum_{i=1}^q\omega_i\log\|\widetilde L_i\|_v\le\sum_{i=1}^q\log^+(|\alpha_i^{-1}|_v)$; and letting $\cB$ be all linearly independent $(k+1)$-subsets $J\subseteq\{1,\dots,q\}$ ($|\cB|\le\binom{q}{k+1}$), \eqref{eq:tik} gives $\delta_0 t_{i_k}(v)\le\delta_0\sum_{J\in\cB}\bigl(\log c_v+\log\|(1,M_J^{-1})\|_v+\sum_{j\in J}\log\|(1,\widetilde L_j)\|_v\bigr)$. Multiplying~\eqref{eq:local-nochka} by $\varepsilon_v$, summing over $v\in M_K^\infty\cup T$, extending the nonnegative error sums to all $v\in M_K$, and applying Proposition~\ref{prop:calculus}(2) together with $\delta_0\le q$ bounds the total error by $d_K E_{\mathrm{N}}(k,q,H(\widetilde L))$. Exponentiating proves~\eqref{eq:nochka-frame}.
\end{proof}

\subsection{Quasi-\texorpdfstring{$T$}{T}-integrality and proof of Theorem~\texorpdfstring{\ref{thm:rv}}{1.1}}\label{subsec:rv-proof}

\begin{definition}[$T$-integral and $C_0$-quasi-$T$-integral points]\label{def:quasi-int}
Let $K$ be a number field of degree $d_K=[K:\Q]$, $T\subset M_K^0$ finite, and $H_1,\dots,H_q\subset\PP^n_K$ defined by $L_1,\dots,L_q\in K^{n+1}\setminus\{0\}$. For $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ and $1\le i\le q$, define the projective-scaling-invariant \emph{$T$-free denominator norm}
\[
  \Delta_T(L_i,\bx)
  :=\prod_{v\in M_K^0\setminus T}\frac{\|L_i\|_v\|\bx\|_v}{|L_i\cdot\bx|_v}\in\Z_{\ge 1},
\]
which equals the absolute norm of the $T$-prime-free part of the integral ideal $(L_i\cdot\bx)\mathfrak a(L_i)^{-1}\mathfrak a(\bx)^{-1}\subseteq\cO_K$ (where $\mathfrak a(\mathbf v):=\sum_{j=0}^n v_j\cO_K$). Given $C_0\ge 0$, $P=[\bx]$ is \emph{$C_0$-quasi-$T$-integral} with respect to $\bigcup_{i=1}^q H_i$ if $\log\Delta_T(L_i,\bx)\le d_K C_0$ for every $1\le i\le q$, equivalently $\Delta_T(L_i,\bx)\le B_0:=\lfloor e^{d_K C_0}\rfloor\in\Z_{\ge 1}$. When $C_0=0$ ($B_0=1$), we call $P$ a \emph{$T$-integral point} ($|L_i\cdot\bx|_v=\|L_i\|_v\|\bx\|_v$ for all $v\in M_K^0\setminus T$ and $1\le i\le q$, i.e., every $L_i(\bx)\in\cO_{K,T}^\times$ for $\cO_{K,T}$-primitive $L_i$ and $\bx$, when such primitive representatives exist; the preceding ideal-theoretic definition requires no such choice). Classical $S$-integral sets in the sense of Vojta~\cite{Vojta1987} and Levin~\cite{Levin2008}, which allow a fixed bounded common denominator, are captured precisely by allowing $C_0\ge 0$. Carrying $C_0=\frac{1}{d_K}\log B_0$ directly rather than enlarging $T$ by all primes of norm at most~$B_0$ avoids adding $\asymp B_0/\log B_0$ primes to $T$ (and a linear-in-$B_0$ contribution to $Q_T$): $B_0$ enters the height bound~\eqref{eq:BRV} only logarithmically and leaves the degeneracy subspaces~\eqref{eq:MW} completely independent of~$B_0$.
\end{definition}

For $1\le n\le m$ and $q\ge 2m-n+2$, define $N_{\mathrm{N}}(m,k):=\lceil 2(2m-k+1)/(k+1)\rceil$ ($1\le k\le n$), $W_{\mathrm{RV}}(n,t;H):=(5^{n+1}(n+2)^2)^t(1+H)$ ($0\le t\le n$), and for $t\in\{0,\dots,n-1\}$ with $k:=n-t\ge 1$ and $q\ge 2m-k+2$,
\begin{multline}\label{eq:Bstep}
  B_{\mathrm{step}}(k,t)
  :=\log(k+1)+W_{\mathrm{RV}}(n,t;H(L))\\
  +\max\!\Biggl(\frac{2(2m-k+1)}{k+1}\Bigl(q(H(L)+C_0)+E_{\mathrm{N}}\bigl(k,q,W_{\mathrm{RV}}(n,t;H(L))\bigr)\Bigr),\\
  \Csub\bigl(k+1,q,d_K,N_{\mathrm{N}}(m,k)\bigr)\bigl(W_{\mathrm{RV}}(n,t;H(L))+\log|D_K|+Q_T\bigr)\Biggr).
\end{multline}

\begin{proof}[Proof of Theorem~\ref{thm:rv}]
We descend along the $2$-sparse tree of Theorem~\ref{thm:tree} starting from $V_0=K^{n+1}$ ($r_0=n+1$). Fix $t\in\{0,\dots,n-1\}$, set $k:=n-t\ge 1$ ($r=k+1\ge 2$), and assume $q\ge 2m-k+2$. Let $V_t=M_{V_t}(K^{k+1})\subset K^{n+1}$ satisfy $1+H(L)+Y_t\le W_{\mathrm{RV}}(n,t;H(L))$, and let $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ be $C_0$-quasi-$T$-integral with $\bx=M_{V_t}\bu$ ($\bu\in K^{k+1}\setminus\{0\}$).

\emph{Step 1: Preservation of $m$-subgeneral position.} Each restricted form $L_i^{(t)}:=M_{V_t}^T L_i\in K^{k+1}$ satisfies $L_i^{(t)}\cdot\bu=L_i\cdot\bx\ne 0$, hence $L_i^{(t)}\ne 0$. If any $m+1$ of the $L_i^{(t)}$ failed to span $K^{k+1}$, they would annihilate some $\bu'\in K^{k+1}\setminus\{0\}$, so the corresponding $m+1$ forms $L_i$ would annihilate $M_{V_t}\bu'\ne 0$, contradicting $m$-subgeneral position in $\PP^n_K$.

\emph{Step 2: Zero-loss integrality inequality.} By Theorem~\ref{thm:tree}(1), $\|\bu\|_v\le\|\bx\|_v$ for all $v\in M_K$, so $|L_i^{(t)}\cdot\bu|_v/\|\bu\|_v\ge|L_i\cdot\bx|_v/\|\bx\|_v$ for all $v\in M_K^0\setminus T$. By Definition~\ref{def:quasi-int} and $H_K(L_i)\ge 1$,
\[
  \left(\prod_{v\in M_K^0\setminus T}\frac{|L_i^{(t)}\cdot\bu|_v}{\|\bu\|_v}\right)^{-1}
  \le e^{d_K C_0}\left(\prod_{v\in M_K^0\setminus T}\|L_i\|_v\right)^{-1}
  \le e^{d_K(H(L)+C_0)}.
\]
The product formula on $L_i^{(t)}\cdot\bu\in K^\times$ gives, for every $1\le i\le q$,
\begin{equation}\label{eq:rv-local}
  \prod_{w\in M_K^\infty}\left(\frac{|L_i^{(t)}\cdot\bu|_w}{\|\bu\|_w}\right)^{m_w}\prod_{v\in T}\frac{|L_i^{(t)}\cdot\bu|_v}{\|\bu\|_v}
  \le\exp\!\bigl(d_K(H(L)+C_0)-d_K h(\bu)\bigr).
\end{equation}

\emph{Step 3: Nochka-weighted Subspace descent.} Since $q\ge 2m-k+2$, Lemma~\ref{lem:nochka} yields Nochka weights $\omega_i\in(0,1]$ with $\sum_i\omega_i=k+1+\delta_0$ and $\frac{k+1}{2m-k+1}\le\delta_0\le q$. As $H(L^{(t)})\le W_{\mathrm{RV}}(n,t;H(L))$, Lemma~\ref{lem:greedy} and~\eqref{eq:rv-local} produce frames $(f_I,f_F)$ (chosen per point $\bu$, which is explicitly permitted by Theorem~\ref{thm:subspace} since it quantifies universally over $(f_I,f_F,\bu)$ with $\Csub$ independent of the frames) such that
\[
  \Lambda(L^{(t)},T,f_I,f_F;\bu)
  \le\exp\!\Bigl(d_K\bigl(q(H(L)+C_0)+E_{\mathrm{N}}(k,q,W_{\mathrm{RV}}(n,t;H(L)))\bigr)-(k+1+\delta_0)d_K h(\bu)\Bigr).
\]
Because $\frac{1}{N_{\mathrm{N}}(m,k)+1}<\frac{k+1}{2(2m-k+1)}\le\frac{\delta_0}{2}$, whenever
\[
  h(\bu)>\frac{2(2m-k+1)}{k+1}\Bigl(q(H(L)+C_0)+E_{\mathrm{N}}\bigl(k,q,W_{\mathrm{RV}}(n,t;H(L))\bigr)\Bigr),
\]
we have $\Lambda(L^{(t)},T,f_I,f_F;\bu)\le\exp\!\bigl(-(k+1+\frac{1}{N_{\mathrm{N}}(m,k)+1})d_K h(\bu)\bigr)$. Theorem~\ref{thm:tree}(2) (with $r=k+1$, $R=q$, $\nu=N_{\mathrm{N}}(m,k)$) then gives either $h(\bx)\le B_{\mathrm{step}}(k,t)$ or $\bx\in V_{t+1}=M_{V_t}(\ker\by^{(t+1)})$ with $1+H(L)+Y_{t+1}\le W_{\mathrm{RV}}(n,t+1;H(L))$.

\emph{Step 4: Termination and enumeration.}
In Part~(1) ($q\ge 2m+1$), $q\ge 2m-k+2$ holds for all $0\le t\le n-1$. If $[\bx]$ never terminates early, it reaches a $1$-dimensional $V_n=K\cdot M_{V_n}$, giving $h(\bx)=h(M_{V_n})\le Y_n\le W_{\mathrm{RV}}(n,n;H(L))$ and proving~\eqref{eq:BRV}. For an exact integer budget $B_0\in\Z_{\ge 1}$ ($C_0=\frac{1}{d_K}\log B_0$), compute an integer $B^*\ge B_{\mathrm{RV}}$, normalize $\bx$ so some entry equals~$1$, enumerate all points of $K^{n+1}$ of height at most $B^*$ via bounded-height minimal polynomials over $\Z$ and factorization over $K$, and decide $L_i\cdot\bx\ne 0$ and $\Delta_T(L_i,\bx)\le B_0$ by exact ideal factorization in $\cO_K$.

In Part~(2) ($n\ge 2$, $2m-n+2\le q\le 2m$), $q\ge 2m-k+2$ holds for $0\le t\le t_{\max}-1$ ($t_{\max}=q-2m+n-1\ge 1$). Every $C_0$-quasi-$T$-integral point violating~\eqref{eq:BRV-deg} descends to $W=\PP(\operatorname{im}M_W)\subsetneq\PP^n_K$ (with $M_W:=M_{V_{t_{\max}}}\in M_{(n+1)\times(k_{\mathrm{desc}}+1)}(K)$) of dimension $k_{\mathrm{desc}}=2m-q+1$ obeying~\eqref{eq:MW}. Even though Lemma~\ref{lem:greedy} selects frames depending on $v\in M_K^\infty\cup T$ and $\bu$, the output hyperplane bound $4^{k+1}(k+2)^2(1+H(L^{(t)}))$ of Theorem~\ref{thm:subspace} depends solely on $(k,H(L^{(t)}))$, so by Theorem~\ref{thm:tree}(3) the finite Northcott superset of all reachable subspaces is computable from $(K,L)$ alone (independent of $T$ and $C_0$, with numerical height envelope~\eqref{eq:MW} independent of $d_K$ and $D_K$); pruning candidates contained in any $H_i$ yields $\cW$.
\end{proof}

\subsection{Comparison with Levin~\texorpdfstring{\cite{Levin2008}}{[Levin 2008]}, endpoint sharpness at \texorpdfstring{$q=2n$}{q=2n}, and an effective Levin bound}\label{subsec:levin-sharp}

For any $q\ge m+1$ hyperplanes in $m$-subgeneral position in $\PP^n_K$, Levin~\cite[Corollary~3A]{Levin2008} proved qualitatively via the ineffective $S$-unit lemma that every set $R$ of $S$-integral points on $\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ satisfies $\dim\overline R\le\lfloor m/(q-m)\rfloor$ (in particular, finiteness for $q\ge 2m+1$). Direct Nochka descent in Theorem~\ref{thm:rv}(2) stops at $k_{\mathrm{desc}}=2m-q+1$ (where $\delta_0$ vanishes), matching Levin's bound at $q=2m$ (dimension~$1$) and lying strictly above $\lfloor m/(q-m)\rfloor$ when $m+2\le q\le 2m-1$ (for instance, at $m=n=4,q=6$, Levin gives~$2$ while $k_{\mathrm{desc}}=3$).

At the finiteness threshold $m=n$, $q=2n$, both bounds give dimension~$1$, which is sharp for suitable configurations and place sets (note that for arbitrary configurations, local divisibility off $T$ can block $T$-integral points on a joining line: e.g., $L_1=X_1$, $L_2=X_2$, $L'_1=X_0$, $L'_2=2X_0+X_1-X_2$ in $\PP^2_\Q$ with $T=\{3\}$ has $|L'_2(\bx)|_2=|2a|_2\le\frac12\|L'_2\|_2\|\bx\|_2$ on $\{[a:b:b]\}$).

\begin{proposition}[Obstruction-free endpoint sharpness at $q=2n$]\label{prop:sharp-2n}
Let $n\ge 1$, let $K$ be any number field, and let $T\subset M_K^0$ be finite with $\rank\cO_{K,T}^\times\ge 1$. Put $M:=n!+1$ and $t_j:=M^j$ \textup{(}$1\le j\le n$\textup{)}, and define $2n$ linear forms over $\Z$ by
\[
  L_i(X):=X_i \quad (1\le i\le n),
  \qquad
  L'_j(X):=X_0+\sum_{k=1}^{n-1}t_j^k X_k-\left(\sum_{k=1}^{n-1}t_j^k\right)X_n \quad (1\le j\le n)
\]
\textup{(}with empty sums equal to~$0$ when $n=1$\textup{)}. Then the $2n$ hyperplanes $H_i=\{L_i=0\}$ and $H'_j=\{L'_j=0\}$ are in general position in $\PP^n_K$, and the joining line $W$ through $[1:0:\dots:0]$ and $[0:1:\dots:1]$ contains the infinite family of pairwise distinct $T$-integral points \textup{(}$C_0=0$, $B_0=1$\textup{)} $\bx(u):=[u:1:\dots:1]$ \textup{(}$u\in\cO_{K,T}^\times$\textup{)}.
\end{proposition}

\begin{proof}
Any $(n+1)$-subset consists of $r\in\{1,\dots,n\}$ forms $\{L_i:i\in I\}$ and $s=n+1-r$ forms $\{L'_j:j\in J\}$ ($J=\{j_1<\dots<j_s\}$). Laplace expansion reduces the determinant (up to sign) to the $s\times s$ determinant $D(I^c,J)$ of $\{L'_j:j\in J\}$ in columns $\{0\}\cup I^c$. If $n\notin I^c$, then $D(I^c,J)=\det(t_{j_a}^{e_b})_{1\le a,b\le s}$ with $0=e_1<\dots<e_s\le n-1$, nonzero by Descartes' rule of signs. If $n\in I^c$, write $I^c=\{k_1<\dots<k_{s-2},n\}$ ($s\ge 2$) and $E:=\{1,\dots,n-1\}\setminus\{k_1,\dots,k_{s-2}\}$. Multilinearity in the last column yields $-D(I^c,J)=\sum_{\ell\in E}\pm\det(t_{j_a}^{e_b(\ell)})$, where $e(\ell)=(0=e_1(\ell)<\dots<e_s(\ell))$ sorts $\{0,k_1,\dots,k_{s-2},\ell\}$. Expanding all determinants gives $|E|\cdot s!=(n+1-s)s!\le n!$ monomials $\pm M^{\sum_{a=1}^s j_a e_{\pi(a)}(\ell)}$. By the rearrangement inequality and pointwise dominance $e_a(\ell)\le e_a(m^*)$ for $m^*:=\max E$, the unique pair $(m^*,\mathrm{id})$ has exponent strictly larger by at least~$1$ than every other monomial; since $M=n!+1>|E|\cdot s!-1$, $|D(I^c,J)|\ge 2>0$.

For $T$-integrality, every $L_i$ and $L'_j$ has integer coefficients with an entry equal to~$1$, so $\|L_i\|_v=\|L'_j\|_v=1$ for all $v\in M_K^0$. For every $u\in\cO_{K,T}^\times$ and $v\in M_K^0\setminus T$, $|u|_v=1$, so $\|\bx(u)\|_v=1$, $|L_i(\bx(u))|_v=1$, and $|L'_j(\bx(u))|_v=|u|_v=1$, giving $\Delta_T(L_i,\bx(u))=\Delta_T(L'_j,\bx(u))=1$ for all $i,j$.
\end{proof}

By combining our setting with the effective $S$-unit theorem of~\cite[Theorem~3.2]{GoelNormForms2026} (which, for any number field $K$, finite $T'\subset M_K^0$, integer $k\ge 2$, and $c_1,\dots,c_k\in K^\times$, deduces solely from Theorem~\ref{thm:subspace} an explicit height bound and finite-time enumeration algorithm for all non-degenerate solutions $(u_1,\dots,u_k)\in(\cO_{K,T'}^\times)^k$ to $c_1 u_1+\dots+c_k u_k=1$ having no nonempty proper vanishing subsum), we also obtain an \emph{effective Levin dimension bound} across the entire range $q\ge m+1$, covering every such point with no bounded-height exceptions and trading the $T$-independence of Theorem~\ref{thm:rv}(2) for the sharp dimension $\lfloor m/(q-m)\rfloor$.

\begin{proposition}[Effective Levin dimension bound via~\cite{GoelNormForms2026}]\label{prop:eff-levin}
Based on Theorem~\ref{thm:subspace} and~\cite[Theorem~3.2]{GoelNormForms2026}, under the hypotheses of Theorem~\ref{thm:rv}, suppose $q\ge m+1$ and $B_0\in\Z_{\ge 1}$ is an exact integer denominator-norm budget. Then there exists an explicitly computable finite collection $\cW_{\mathrm{Levin}}$ of $K$-linear projective subspaces $W\subseteq\PP^n_K$, each of dimension
\[
  \dim W\le\left\lfloor\frac{m}{q-m}\right\rfloor,
\]
covering \emph{every} point $P=[\bx]\in\PP^n(K)\setminus\bigcup_{i=1}^q H_i$ satisfying $\Delta_T(L_i,\bx)\le B_0$ for all $1\le i\le q$ \textup{(}with no bounded-height exceptions; the heights of subspaces in $\cW_{\mathrm{Levin}}$ depend explicitly on $K$, $L$, $T$, and $B_0$\textup{)}.
\end{proposition}

\begin{proof}
Enlarge $T$ to the explicit finite set $T':=T\cup\{v\in M_K^0:\Nm(\mathfrak p_v)\le B_0\text{ or }\exists\,i,\,\|L_i\|_v\ne 1\}$ (for $B_0=1$, $Q_{T'}\le Q_T+2q d_K H(L)$). For every point $[\bx]$ with $\Delta_T(L_i,\bx)\le B_0$ ($1\le i\le q$) and every $v\in M_K^0\setminus T'$, we have $\|L_i\|_v=1$ and $\Nm(\mathfrak p_v)>B_0$, forcing $|L_i\cdot\bx|_v=\|\bx\|_v$ for all $i$; hence $L_i(\bx)/L_j(\bx)\in\cO_{K,T'}^\times$ for all $1\le i,j\le q$.

We maintain a finite tree of states $(W,\mathcal P)$, where $W\subseteq K^{n+1}$ is an explicitly represented $K$-linear subspace not contained in any $H_i$ and $\mathcal P=\{I_1,\dots,I_r\}$ is a partition of $\{1,\dots,q\}$ such that on $W$ each $\{L_i|_W:i\in I_\ell\}$ consists of explicitly computed scalar multiples of a chosen representative $M_\ell:=L_{i_\ell}|_W\in W^*\setminus\{0\}$. Start at $(K^{n+1},\{\{1\},\dots,\{q\}\})$. At a state $(W,\mathcal P)$, if $M_1,\dots,M_r$ are linearly dependent in $W^*$, choose a minimal nontrivial relation $\sum_{\ell\in J}a_\ell M_\ell=0$ on $W$ ($|J|\ge 2$, $a_\ell\in K^\times$):
\begin{itemize}
  \item If $|J|=2$ ($J=\{\ell_1,\ell_2\}$), then $M_{\ell_2}=-(a_{\ell_1}/a_{\ell_2})M_{\ell_1}$ identically on $W$; merge $I_{\ell_1}$ and $I_{\ell_2}$, strictly decreasing $r$.
  \item If $|J|\ge 3$, then for every $\bx\in W\setminus\bigcup_i H_i$, choosing an inclusion-minimal nonempty subset $J'\subseteq J$ with $\sum_{\ell\in J'}a_\ell M_\ell(\bx)=0$ yields $|J'|\ge 2$. Pick $\ell_1\in J'$. If $|J'|=2$ ($J'=\{\ell_1,\ell_2\}$), then directly $M_{\ell_2}(\bx)=-(a_{\ell_1}/a_{\ell_2})M_{\ell_1}(\bx)$, giving a single linear equation with no $S$-unit theorem needed. If $|J'|\ge 3$, dividing by $-a_{\ell_1}M_{\ell_1}(\bx)$ yields a non-degenerate $(|J'|-1)$-variable $T'$-unit equation $\sum_{\ell\in J'\setminus\{\ell_1\}}(-a_\ell/a_{\ell_1})\bigl(M_\ell(\bx)/M_{\ell_1}(\bx)\bigr)=1$ with $|J'|-1\ge 2$; by~\cite[Theorem~3.2]{GoelNormForms2026}, the finite set of all non-degenerate solution tuples $(\lambda_\ell)_{\ell\in J'\setminus\{\ell_1\}}\in(\cO_{K,T'}^\times)^{|J'|-1}$ is explicitly computable. In either case, for each subset $J'\subseteq J$ ($|J'|\ge 2$) and each solution tuple, intersect $W$ with $M_\ell(\bx)=\lambda_\ell M_{\ell_1}(\bx)$ ($\ell\in J'\setminus\{\ell_1\}$), prune if the resulting subspace lies in some $H_i$, and merge $\{I_\ell:\ell\in J'\}$ into a single class, strictly decreasing $r$.
\end{itemize}
Since $r$ strictly decreases at every branch, the tree terminates in at most $q-1$ steps at an explicit finite set of terminal states $(W,\{I_1,\dots,I_r\})$ whose projectivizations $\PP(W)$ form the finite collection $\cW_{\mathrm{Levin}}$ covering every $B_0$-quasi-$T$-integral point. At any terminal state with projective dimension $k:=\dim\PP(W)\ge 0$, the forms $M_1,\dots,M_r\in W^*$ are $K$-linearly independent ($r\le k+1$) and span $W^*$ (by $m$-subgeneral position since $q\ge m+1$), so $r=k+1$. If $k\ge 1$, then for every $1\le j\le k+1$ the union $\bigcup_{\ell\ne j}I_\ell$ spans only a $k$-dimensional subspace of $W^*$, hence cannot span $W^*$ and therefore has cardinality at most $m$ (again by $m$-subgeneral position on $W$). Summing over all $j=1,\dots,k+1$ gives
\[
  k q=\sum_{j=1}^{k+1}\sum_{\ell\ne j}|I_\ell|\le(k+1)m,
\]
whence $k(q-m)\le m$, i.e., $\dim\PP(W)=k\le\lfloor m/(q-m)\rfloor$.
\end{proof}
\section{Galois-closure lifting and effective Schmidt--Schlickewei approximation}\label{sec:schmidt}

In this section we prove the exact zero-exponent-loss Galois-closure lift (Lemma~\ref{lem:galois-lift}), record the explicit Liouville bound (Lemma~\ref{lem:liouville}), establish the algebraic subspace-degeneracy bound governing complex non-real approximation (Lemma~\ref{lem:rmax}), and prove Theorems~\ref{thm:lin}, \ref{thm:alg}, and~\ref{thm:sim} together with Corollary~\ref{cor:enum-mahler}.

\subsection{Exact Galois-closure lifting and Liouville bound}\label{subsec:galois-lift}

When $\bx\in K^r$ while the linear forms $L_v$ have coefficients in a finite extension $E/K$, placing a single form $L_v$ at one place of $E$ above $v$ loses a factor $[E:K]$ in the exponent. Lemma~\ref{lem:galois-lift} recovers the full $[E:K]$-th power simultaneously across every archimedean and non-archimedean place.

\begin{lemma}[Exact Galois-closure lift]\label{lem:galois-lift}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $E/K$ be a finite Galois extension of relative degree $s=[E:K]$ \textup{(}so $d_E:=[E:\Q]=s d_K$\textup{)}, and let $T\subset M_K^0$ be finite. Put $T_E:=\{w\in M_E^0:w\mid v\text{ for some }v\in T\}$. For each $v\in M_K^\infty\cup T$:
\begin{itemize}
  \item fix a place $\tilde v\in M_E$ lying over $v$, and define the unique extension $|\cdot|_v^{\mathrm{ext}}$ of $|\cdot|_v$ to $E$ along $\tilde v$ by $|a|_v^{\mathrm{ext}}:=|a|_{\tilde v}$ if $v\in M_K^\infty$ and $|a|_v^{\mathrm{ext}}:=|a|_{\tilde v}^{1/(e_v f_v)}$ if $v\in T$ \textup{(}where $e_v,f_v$ are the ramification index and inertia degree of $\tilde v\mid v$, so $|a|_v^{\mathrm{ext}}=|a|_v$ for all $a\in K$\textup{)};
  \item suppose $L_{v,1},\dots,L_{v,r}\in E^r$ are $E$-linearly independent with $\max_{v,i}h(1,L_{v,i})\le H_0$.
\end{itemize}
Then there exist a finite family $\cL_E\subset E^r$ of size $|\cL_E|\le s r(d_K+|T|)$ with $H(\cL_E)\le H_0$ and frame assignments $(f_I,f_F)$ of $E$-linearly independent $r$-tuples from $\cL_E$ at every $w\in M_E^\infty\cup T_E$ such that:
\begin{enumerate}
  \item $Q_{T_E}\le s\,Q_T$; and
  \item for every $\bx\in K^r\setminus\{0\}$,
  \begin{equation}\label{eq:galois-lift}
    \Lambda(\cL_E,T_E,f_I,f_F;\bx)
    =\left[\left(\prod_{v\in M_K^\infty}\prod_{i=1}^r\left(\frac{|L_{v,i}\cdot\bx|_v^{\mathrm{ext}}}{\|\bx\|_v}\right)^{m_v}\right)
           \left(\prod_{v\in T}\prod_{i=1}^r\frac{|L_{v,i}\cdot\bx|_v^{\mathrm{ext}}}{\|\bx\|_v}\right)\right]^s.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
\draw[rounded corners=3pt, draw=navy!70, fill=navy!5, line width=0.6pt]
  (0.0,0.0) rectangle (4.55,4.24);
\node[font=\footnotesize\bfseries, text=navy, anchor=west] at (0.20,3.88) {Base field $K$ ($d_K$)};
\node[font=\scriptsize, text=slate!95!black, anchor=west] at (0.20,3.46) {$\bx\in K^r\setminus\{0\}$, $\sigma(\bx)=\bx$};
\draw[rounded corners=2pt, draw=navy!55, fill=white, line width=0.45pt]
  (0.20,2.14) rectangle (4.35,3.20);
\node[font=\scriptsize\bfseries, text=navy, anchor=center] at (2.28,2.94) {Place $v\in M_K^\infty\cup T$};
\node[font=\tiny, text=slate!90, anchor=center] at (2.28,2.62) {Frame $\{L_{v,1},\dots,L_{v,r}\}\subset E^r$};
\node[font=\tiny, text=slate!80, anchor=center] at (2.28,2.32) {extended norm $|\cdot|_v^{\mathrm{ext}}$};

\draw[rounded corners=2pt, draw=newgreen!75!black, fill=priorgreen!30, line width=0.55pt]
  (0.18,0.24) rectangle (4.37,1.52);
\node[font=\tiny\bfseries, text=newgreen!85!black, anchor=center] at (2.28,1.24) {Trace descent (Prop.~\ref{prop:calculus}(4))};
\node[font=\tiny, text=slate!95!black, anchor=center] at (2.28,0.88) {$\by_K=\Tr_{E/K}(y_{j_0}^{-1}\by_E)\in K^r$};
\node[font=\tiny, text=slate!85, anchor=center] at (2.28,0.50) {$h(\by_K)\le\log s+s h(\by_E)$};

\draw[->, line width=1.0pt, navy] (4.60,2.74) -- (5.80,3.30);
\draw[->, line width=1.0pt, navy] (4.60,2.64) -- (5.80,2.64);
\draw[->, line width=1.0pt, navy] (4.60,2.54) -- (5.80,1.98);
\node[font=\tiny\bfseries, text=navy, anchor=south] at (5.20,3.18) {$w_1\mid v$};
\node[font=\tiny, text=slate!80, anchor=north] at (5.22,1.88) {$g_v$ places};

\draw[rounded corners=3pt, draw=gold!80!black, fill=gold!7, line width=0.6pt]
  (5.85,0.0) rectangle (10.95,4.24);
\node[font=\scriptsize\bfseries, text=gold!85!black, anchor=west] at (6.02,3.88) {Galois closure $E/K$ ($s=[E:K]$)};

\draw[rounded corners=2pt, draw=gold!70!black, fill=white, line width=0.45pt]
  (6.02,3.06) rectangle (10.78,3.48);
\node[font=\tiny, text=slate!95!black, anchor=center] at (8.40,3.27)
  {$w_1\mid v$: $L_{w_1,i}=\sigma_{w_1}^{-1}(L_{v,i})$};
\draw[rounded corners=2pt, draw=gold!70!black, fill=white, line width=0.45pt]
  (6.02,2.48) rectangle (10.78,2.90);
\node[font=\tiny, text=slate!95!black, anchor=center] at (8.40,2.69)
  {$w_2\mid v$: $L_{w_2,i}=\sigma_{w_2}^{-1}(L_{v,i})$};
\draw[rounded corners=2pt, draw=gold!70!black, fill=white, line width=0.45pt]
  (6.02,1.90) rectangle (10.78,2.32);
\node[font=\tiny, text=slate!95!black, anchor=center] at (8.40,2.11)
  {$w_{g_v}\mid v$: $L_{w_{g_v},i}=\sigma_{w_{g_v}}^{-1}(L_{v,i})$};
\node[font=\tiny\bfseries, text=navy, anchor=center] at (8.40,1.68)
  {Each $w\mid v$: $|L_{w,i}\cdot\bx|_w=|L_{v,i}\cdot\bx|_{\tilde v}$};

\draw[rounded corners=2pt, draw=gold!80!black, fill=white, line width=0.55pt]
  (6.02,0.24) rectangle (10.78,1.48);
\node[font=\scriptsize\bfseries, text=gold!85!black, anchor=center] at (8.40,1.22) {Exact zero-loss $s$-th power};
\node[font=\scriptsize, text=slate!95!black, anchor=center] at (8.40,0.86) {$\Lambda(\cL_E,T_E;\bx)=[\text{base product}]^s$};
\node[font=\tiny, text=slate!85, anchor=center] at (8.40,0.48) {$\sum_{w\mid v}m_w=s m_v$,\quad $e_v f_v g_v=s$};

\draw[->, line width=1.0pt, navy] (11.00,2.64) -- (11.64,2.64);

\draw[rounded corners=3pt, draw=newgreen!75!black, fill=priorgreen!24, line width=0.65pt]
  (11.70,0.0) rectangle (16.18,4.24);
\node[font=\footnotesize\bfseries, text=newgreen!85!black, anchor=west] at (11.90,3.88) {Theorem~\ref{thm:subspace} over $E$};
\node[font=\scriptsize, text=slate!95!black, anchor=west] at (11.90,3.38) {$d_E h(\bx)=s d_K h(\bx)$};
\node[font=\scriptsize, text=slate!95!black, anchor=west] at (11.90,2.98) {$|\cL_E|\le s r(d_K+|T|)$};
\node[font=\scriptsize, text=slate!95!black, anchor=west] at (11.90,2.58) {$Q_{T_E}\le s Q_T$,\; $H(\cL_E)\le H_0$};
\draw[->, line width=0.9pt, newgreen!85!black] (13.94,2.30) -- (13.94,1.58);
\draw[rounded corners=2pt, draw=newgreen!75!black, fill=white, line width=0.55pt]
  (11.88,0.24) rectangle (16.00,1.52);
\node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=center] at (13.94,1.24) {Hyperplane $\by_E\in E^r$};
\node[font=\tiny, text=slate!95!black, anchor=center] at (13.94,0.86) {$\by_E\cdot\bx=0$};
\node[font=\tiny, text=slate!85, anchor=center] at (13.94,0.48) {$h(\by_E)\le 4^r(r+1)^2(1+H_0)$};

\draw[->, line width=1.05pt, newgreen!85!black] (11.88,0.88) -- (11.32,0.88) -- (11.32,-0.32) -- (2.28,-0.32) -- (2.28,0.24);
\node[font=\tiny\bfseries, text=newgreen!85!black, fill=white, inner sep=1.5pt] at (6.80,-0.32) {trace descent $\Tr_{E/K}$ back into $K^r$};
\end{tikzpicture}
\caption{Exact Galois-closure lift (Lemma~\ref{lem:galois-lift}) and trace descent (Proposition~\ref{prop:calculus}(4)). Assigning $\sigma_w^{-1}(L_{v,i})$ across all $g_v$ places $w\mid v$ raises the base normalized product to the exact $s$-th power, matching $d_E=s d_K$ with zero exponent loss; Theorem~\ref{thm:subspace} over $E$ outputs a bounded-height hyperplane $\by_E\in E^r$ that descends via $\Tr_{E/K}$ back into $K^r$.}
\label{fig:galois}
\end{figure}

\begin{proof}
Define $\cL_E:=\{\sigma(L_{v,i}):v\in M_K^\infty\cup T,\,1\le i\le r,\,\sigma\in\Gal(E/K)\}$. Since $|M_K^\infty|\le d_K$ and $|\Gal(E/K)|=s$, we have $|\cL_E|\le s r(d_K+|T|)$, and Galois invariance of heights yields $H(\cL_E)\le H_0$. For each $v\in T$, the $g_v$ primes above $\mathfrak p_v$ share ramification index $e_v$ and inertia degree $f_v$ with $e_v f_v g_v=s$, so $\sum_{w\mid v}\log\Nm_{E/\Q}(\mathfrak P_w)=g_v f_v\log\Nm_{K/\Q}(\mathfrak p_v)\le s\log\Nm_{K/\Q}(\mathfrak p_v)$; summing over $v\in T$ gives~(1).

Fix $v\in M_K^\infty\cup T$ and any $w\in M_E$ lying over $v$.
\begin{itemize}
  \item \emph{Case $v\in M_K^\infty$:} Let $\tilde\iota_v\colon E\hookrightarrow\C$ represent $\tilde v$, and put $\iota_v:=\tilde\iota_v|_K$. Choose $\tau_w\colon E\hookrightarrow\C$ representing $w$; replacing $\tau_w$ by $\overline{\tau_w}$ if needed, we have $\tau_w|_K=\iota_v$. Since $E/K$ is Galois, pick $\sigma_w\in\Gal(E/K)$ with $\tau_w=\tilde\iota_v\circ\sigma_w$ and assign the $E$-linearly independent frame $L_{w,i}:=\sigma_w^{-1}(L_{v,i})\in\cL_E$ at $w$. For $\bx\in K^r\setminus\{0\}$, $\sigma_w(\bx)=\bx$, so $|L_{w,i}\cdot\bx|_w=|\tilde\iota_v(L_{v,i}\cdot\bx)|=|L_{v,i}\cdot\bx|_v^{\mathrm{ext}}$ and $\|\bx\|_w=\|\bx\|_v$. Since $\sum_{w\mid v}m_w=s m_v$, multiplying over $w\mid v$ yields $\prod_{w\mid v}\prod_{i=1}^r(|L_{w,i}\cdot\bx|_w/\|\bx\|_w)^{m_w}=\bigl(\prod_{i=1}^r(|L_{v,i}\cdot\bx|_v^{\mathrm{ext}}/\|\bx\|_v)^{m_v}\bigr)^s$.
  \item \emph{Case $v\in T$:} Since $\Gal(E/K)$ acts transitively on the $g_v$ primes above $\mathfrak p_v$, choose $\sigma_w\in\Gal(E/K)$ with $\sigma_w(\mathfrak P_w)=\mathfrak P_{\tilde v}$ and assign $L_{w,i}:=\sigma_w^{-1}(L_{v,i})\in\cL_E$ at $w$. For $\bx\in K^r\setminus\{0\}$, $\sigma_w(\bx)=\bx$, giving $|L_{w,i}\cdot\bx|_w=|L_{v,i}\cdot\bx|_{\tilde v}=(|L_{v,i}\cdot\bx|_v^{\mathrm{ext}})^{e_v f_v}$ and $\|\bx\|_w=\|\bx\|_v^{e_v f_v}$. Multiplying over the $g_v$ places $w\mid v$ and using $e_v f_v g_v=s$ gives $\prod_{w\mid v}\prod_{i=1}^r|L_{w,i}\cdot\bx|_w/\|\bx\|_w=\bigl(\prod_{i=1}^r|L_{v,i}\cdot\bx|_v^{\mathrm{ext}}/\|\bx\|_v\bigr)^s$.
\end{itemize}
Multiplying over all $v\in M_K^\infty\cup T$ proves~\eqref{eq:galois-lift}.
\end{proof}

\begin{lemma}[Explicit Liouville lower bound]\label{lem:liouville}
Let $E$ be a number field of degree $d_E=[E:\Q]$ with a fixed embedding $E\hookrightarrow\C$, let $\alpha_0,\dots,\alpha_n\in E$, and let $\bx=(x_0,\dots,x_n)\in\Z^{n+1}\setminus\{0\}$ satisfy $\beta:=\sum_{j=0}^n x_j\alpha_j\ne 0$. Then
\begin{equation}\label{eq:liouville}
  |\beta|\ge\exp\!\left(-d_E\left(\log(n+1)+\sum_{j=0}^n h(\alpha_j)+\log\|\bx\|_\infty\right)\right).
\end{equation}
\end{lemma}

\begin{proof}
At $w\in M_E^\infty$, $\max(1,|\beta|_w)\le(n+1)\|\bx\|_\infty\prod_{j=0}^n\max(1,|\alpha_j|_w)$; at $v\in M_E^0$, since $x_j\in\Z$, $\max(1,|\beta|_v)\le\prod_{j=0}^n\max(1,|\alpha_j|_v)$. Multiplying over $M_E$ gives $h(\beta)\le\log(n+1)+\sum_{j=0}^n h(\alpha_j)+\log\|\bx\|_\infty$. If $|\beta|\ge 1$ then~\eqref{eq:liouville} is trivial; if $|\beta|<1$ then the product formula at the place $w_0\in M_E^\infty$ of the fixed embedding ($m_{w_0}\in\{1,2\}$) gives $|\beta|^{-1}\le H_E(\beta)^{1/m_{w_0}}\le e^{d_E h(\beta)}$.
\end{proof}

\subsection{Maximal real-proportional subspace dimension for non-real \texorpdfstring{$\xi$}{xi}}\label{subsec:rmax}

To obtain the sharp complex non-real exponent in Theorem~\ref{thm:alg} ($2\le n<D$)---respecting the even-$n$ real-subfield dichotomy of Bugeaud and Evertse~\cite{BugeaudEvertse2009}, where $(n-1)/2$ fails when $\xi$ has a $(k+1)$-dimensional real-proportional subspace ($\xi=\sqrt{2}+i$ for $n=2$, or $\xi=i\,2^{1/(2k+2)}$ of degree $2k+2$ by Eisenstein for $n=2k$)---we prove an elementary bound.

\begin{lemma}[Maximal real-proportional subspace dimension]\label{lem:rmax}
Let $\xi\in\C\setminus\R$ be a complex non-real algebraic number of degree $D>n\ge 1$ over $\Q$, and let $L_\xi,L_{\bar\xi}\colon\Q[X]_{\le n}\to\C$ denote evaluation at $\xi$ and $\bar\xi$. Put
\[
  r_{\max}(\xi,n):=\max\Bigl\{\dim_\Q V:V\subseteq\Q[X]_{\le n},\;L_\xi|_V\text{ and }L_{\bar\xi}|_V\text{ are }\C\text{-linearly dependent}\Bigr\}.
\]
Then
\begin{equation}\label{eq:rmax-bound}
  r_{\max}(\xi,n)\le\min\!\left(\left\lfloor\frac{n}{2}\right\rfloor+1,\;[\Q(\xi)\cap\R:\Q]\right).
\end{equation}
In particular, $\mu(\xi,n):=\max\bigl(\frac{n-1}{2},\,r_{\max}(\xi,n)-1\bigr)$ lies in $\{\frac{n-1}{2},\frac{n}{2}\}$, satisfies $\mu(\xi,n)\le\lfloor n/2\rfloor$ always, equals $\frac{n-1}{2}$ for every odd $n\ge 1$ and whenever $[\Q(\xi)\cap\R:\Q]\le n/2$, and for $n=2$ satisfies
\[
  r_{\max}(\xi,2)=2\iff 1,\;\xi+\bar\xi,\;\xi\bar\xi\text{ are }\Q\text{-linearly dependent}
\]
\textup{(}so $\mu(\xi,2)=\frac12$ if and only if $1,\xi+\bar\xi,\xi\bar\xi$ are $\Q$-linearly independent, and $\mu(\xi,2)=1$ otherwise\textup{)}.
\end{lemma}

\begin{proof}
Let $V\subseteq\Q[X]_{\le n}$ be a $\Q$-subspace on which $L_\xi|_V$ and $L_{\bar\xi}|_V$ are $\C$-linearly dependent. Since $D>n$, neither form vanishes on $V\setminus\{0\}$, so there exists $\lambda\in\C^\times$ with $P(\bar\xi)=\lambda P(\xi)$ for all $P\in V$.
\begin{enumerate}
  \item \emph{Bound $\dim_\Q V\le\lfloor n/2\rfloor+1$:} We claim $V\cap(X\cdot V)=\{0\}$. If $P=X Q\in V\cap(X\cdot V)$ with $Q\in V\setminus\{0\}$, then $\lambda\xi Q(\xi)=P(\bar\xi)=\bar\xi Q(\bar\xi)=\lambda\bar\xi Q(\xi)$; since $\lambda Q(\xi)\ne 0$, this forces $\xi=\bar\xi$, contradicting $\xi\notin\R$. Because $V$ and $X\cdot V$ both lie inside $\Q[X]_{\le n+1}$ (dimension $n+2$), $2\dim_\Q V=\dim_\Q(V\oplus X\cdot V)\le n+2$, giving $\dim_\Q V\le\lfloor n/2\rfloor+1$.
  \item \emph{Bound $\dim_\Q V\le[\Q(\xi)\cap\R:\Q]$:} Fix $P_0\in V\setminus\{0\}$. For every $P\in V$, $\overline{P(\xi)/P_0(\xi)}=P(\bar\xi)/P_0(\bar\xi)=P(\xi)/P_0(\xi)\in\R$, so $P\mapsto P(\xi)/P_0(\xi)$ is an injective $\Q$-linear map $V\hookrightarrow\Q(\xi)\cap\R$.
  \item \emph{Exact $n=2$ criterion:} Write $s:=\xi+\bar\xi$ and $p:=\xi\bar\xi$. If $V=\ker(c_0,c_1,c_2)$ ($\bc\in\Q^3\setminus\{0\}$) obeys $P(\bar\xi)=\lambda P(\xi)$, then $(1-\lambda,\bar\xi-\lambda\xi,\bar\xi^2-\lambda\xi^2)=\kappa(c_0,c_1,c_2)$ for some $\kappa\in\C^\times$ (since $\bar\xi\ne\xi$), and $\xi^2-s\xi+p=0=\bar\xi^2-s\bar\xi+p$ forces $c_2-c_1 s+c_0 p=0$. Conversely, if $c_2-c_1 s+c_0 p=0$ with $\bc\in\Q^3\setminus\{0\}$, then $(c_0,c_1)\ne(0,0)$: if $c_0=0$ then $s=c_2/c_1\in\Q$ and $V=\operatorname{span}_\Q\{1,X^2-sX\}$ has $P(\xi)\in\R$; if $c_0\ne 0$ then $c_0\xi^2-c_2=s(c_0\xi-c_1)$ and $V=\operatorname{span}_\Q\{c_0 X^2-c_2,c_0 X-c_1\}$ has $L_\xi|_V$ proportional to $L_{\bar\xi}|_V$.\qedhere
\end{enumerate}
\end{proof}

\subsection{Proofs of Theorems~\texorpdfstring{\ref{thm:lin}, \ref{thm:alg}, and~\ref{thm:sim}}{1.2, 1.3, and 1.4} and Corollary~\texorpdfstring{\ref{cor:enum-mahler}}{1.5}}\label{subsec:schmidt-proofs}

Throughout, for a nonzero $P(X)=\sum_{j=0}^e a_j X^j\in\Z[X]$ we write $H_{\mathrm{naive}}(P):=\max_{0\le j\le e}|a_j|$; for an algebraic number $\alpha\in\overline\Q$ of degree $e=[\Q(\alpha):\Q]$ with primitive minimal polynomial $P_\alpha\in\Z[X]$ (positive leading coefficient), $H_{\mathrm{naive}}(\alpha):=H_{\mathrm{naive}}(P_\alpha)$ and $H(\alpha)=e^{h(\alpha)}$ satisfy
\begin{equation}\label{eq:mahler-naive}
  \frac{H(\alpha)^e}{\sqrt{e+1}}\le H_{\mathrm{naive}}(\alpha)\le 2^e H(\alpha)^e
\end{equation}
\cite[Lemma~1.6.7]{BombieriGubler2006}. For $t\in\R$, $\|t\|:=\min_{p\in\Z}|t-p|\in[0,1/2]$. Recall $W_{\mathrm{lin}}(n,s,t;H_0):=(s\cdot 5^{n+1}(n+2)^2)^t(1+H_0)$.

\begin{proof}[Proof of Theorem~\ref{thm:lin}]
We descend along the $2$-sparse tree over $K$ from $V_0=K^{n+1}$. At depth $t\in\{0,\dots,n-1\}$ ($r:=n+1-t\ge 2$), suppose $V_t=M_{V_t}(K^r)\subset K^{n+1}$ obeys $1+H_0+Y_t\le W_{\mathrm{lin}}(n,s,t;H_0)$ and $\bx=M_{V_t}\bu\in V_t\setminus\{0\}$ ($\bu\in K^r\setminus\{0\}$) satisfies~\eqref{eq:lin-hyp}.

\emph{Step 1: Restricted frames.} For each $v\in S_0$, $L_v^{(t)}:=M_{V_t}^T L_v\in E^r$ is nonzero because $M_{V_t}$ has rank~$r$ over $K$ and $1,\alpha_{v,1},\dots,\alpha_{v,n}$ are $K$-linearly independent. Pick $j_v\in\{1,\dots,r\}$ where the $j_v$-th entry of $L_v^{(t)}$ is nonzero, and assign the $E$-linearly independent $r$-frame $\{L_v^{(t)}\}\cup\{e_j^*:j\ne j_v\}$ at $v\in S_0$, and $\{e_1^*,\dots,e_r^*\}$ at $v\in(M_K^\infty\cup T)\setminus S_0$. By Theorem~\ref{thm:tree}(1) over $E$, every form has height at most $H_0+Y_t$.

\emph{Step 2: Local norm transfer.} By Theorem~\ref{thm:tree}(1), $H_K(\bx)\ge H_K(\bu)$. We also have $\|\bx\|_w\le r\|(1,M_{V_t})\|_w\|\bu\|_w$ for $w\in M_K^\infty$ and $\|\bx\|_v\le\|(1,M_{V_t})\|_v\|\bu\|_v$ for $v\in M_K^0$. Since $\|(1,M_{V_t})\|_v\ge 1$ and $|u_j|_v/\|\bu\|_v\le 1$ at every place, multiplying over $v\in S_0$ gives
\[
  \left(\prod_{v\in S_0\cap M_K^\infty}\left(\frac{|L_v^{(t)}\cdot\bu|_v^{\mathrm{ext}}}{\|\bu\|_v}\right)^{m_v}\right)
  \left(\prod_{v\in S_0\cap T}\frac{|L_v^{(t)}\cdot\bu|_v^{\mathrm{ext}}}{\|\bu\|_v}\right)
  \le\exp\!\bigl(d_K(\log r+Y_t)-(n+1+\varepsilon)d_K h(\bu)\bigr).
\]

\emph{Step 3: Galois lift and trace descent.} Apply Lemma~\ref{lem:galois-lift} over $E/K$ ($|\cL_E|\le s r(d_K+|T|)\le R_E$, $H(\cL_E)\le H_0+Y_t$, $Q_{T_E}\le s Q_T$):
\[
  \Lambda(\cL_E,T_E,f_I,f_F;\bu)\le\exp\!\bigl(d_E(\log r+Y_t)-(n+1+\varepsilon)d_E h(\bu)\bigr).
\]
Since $r\le n+1$ and $\frac{1}{N_\varepsilon+1}\le\frac{\varepsilon}{2}$, whenever $h(\bu)>\frac{2}{\varepsilon}(\log r+Y_t)$ we have $(n+1+\varepsilon)h(\bu)-(\log r+Y_t)\ge(r+\frac{1}{N_\varepsilon+1})h(\bu)$. Applying Theorem~\ref{thm:subspace} over $E$ (using monotonicity of $\Csub$ in $R$ to replace $|\cL_E|$ by $R_E$), either $h(\bu)\le\max\bigl(\frac{2}{\varepsilon}(\log r+Y_t),\,\Csub(r,R_E,d_E,N_\varepsilon)(1+H_0+Y_t+\log|D_E|+s Q_T)\bigr)$---giving $h(\bx)\le\log r+Y_t+h(\bu)\le B_{\mathrm{lin}}$---or there exists $\by_E\in E^r\setminus\{0\}$ with $\by_E\cdot\bu=0$ and $h(\by_E)\le 4^r(r+1)^2(1+H_0+Y_t)$. Proposition~\ref{prop:calculus}(4) yields $\by^{(t+1)}\in K^r\setminus\{0\}$ with $\by^{(t+1)}\cdot\bu=0$ and $h(\by^{(t+1)})\le\log s+s\cdot 4^r(r+1)^2(1+H_0+Y_t)$, so $1+H_0+Y_{t+1}\le(1+\log 2+\log s+s\cdot 4^r(r+1)^2)(1+H_0+Y_t)\le W_{\mathrm{lin}}(n,s,t+1;H_0)$. Reaching $t=n$ ($r=1$) gives $h(\bx)=h(M_{V_n})\le Y_n\le W_{\mathrm{lin}}(n,s,n;H_0)\le B_{\mathrm{lin}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alg}]
\emph{Part~(1): Polynomial evaluation.} Let $P(X)=\sum_{j=0}^n a_j X^j\in\Z[X]$ be nonzero, write $g:=\gcd(a_0,\dots,a_n)\ge 1$, and set $P_0:=g^{-1}P$ with primitive coefficient vector $\bx=(x_0,\dots,x_n)\in\Z^{n+1}\setminus\{0\}$, so $H_\Q(\bx)=\|\bx\|_\infty=H_{\mathrm{naive}}(P_0)$ and $h(\bx)=\log H_{\mathrm{naive}}(P_0)$. Since $D>n$, $1,\xi,\dots,\xi^n\in E$ are $\Q$-linearly independent with $h(1,1,\xi,\dots,\xi^n)\le n h(\xi)=H_\xi$.

We claim that if $|P_0(\xi)|\le H_{\mathrm{naive}}(P_0)^{-(\mu+\varepsilon)}$, then $\log H_{\mathrm{naive}}(P_0)\le B_{\mathrm{poly}}(\xi,n,\varepsilon)$:
\begin{itemize}
  \item \emph{Real case ($\xi\in\R$, $\mu=n$):} Then $|L_\xi(\bx)|/\|\bx\|_\infty\le H_\Q(\bx)^{-(n+1+\varepsilon)}$, so Theorem~\ref{thm:lin} ($K=\Q$, $T=\emptyset$, $S_0=\{\infty\}$) immediately yields $\log H_{\mathrm{naive}}(P_0)\le B_{\mathrm{poly}}(\xi,n,\varepsilon)$.
  \item \emph{Complex non-real case ($\xi\in\C\setminus\R$, $\mu=\max(\frac{n-1}{2},r_{\max}(\xi,n)-1)$):} Since $E$ is the Galois closure of $\Q(\xi)$, $\bar\xi\in E$, $h(1,L_{\bar\xi})=h(1,L_\xi)=H_\xi$, and $|L_\xi(\bx)|/\|\bx\|_\infty=|L_{\bar\xi}(\bx)|/\|\bx\|_\infty\le H_\Q(\bx)^{-(\mu+1+\varepsilon)}$. Descend along the $2$-sparse tree over $\Q$ as in Theorem~\ref{thm:lin}. At depth $t\in\{0,\dots,n-1\}$ ($r:=n+1-t\ge 2$, $\bx=M_{V_t}\bu$):
  \begin{enumerate}
    \item[\emph{Branch A}] ($L_\xi^{(t)},L_{\bar\xi}^{(t)}\in E^r$ are $E$-linearly independent): Pick indices $j_1\ne j_2$ where the $2\times 2$ minor of $(L_\xi^{(t)},L_{\bar\xi}^{(t)})$ is nonzero, and form the $E$-linearly independent $r$-frame $\{L_\xi^{(t)},L_{\bar\xi}^{(t)}\}\cup\{e_j^*:j\notin\{j_1,j_2\}\}$ at $v=\infty$. Transferring $\|\bx\|_\infty\le r\|(1,M_{V_t})\|_\infty\|\bu\|_\infty$ twice and applying Lemma~\ref{lem:galois-lift} over $E/\Q$ ($|\cL_E|\le d_E r\le R_E$) gives
    \[
      \Lambda(\cL_E,\emptyset,f_I,\emptyset;\bu)
      \le\exp\!\Bigl(d_E\bigl(2(\log r+Y_t)-2(\mu+1+\varepsilon)h(\bu)\bigr)\Bigr).
    \]
    Since $2(\mu+1+\varepsilon)\ge n+1+2\varepsilon\ge r+2\varepsilon$, whenever $h(\bu)>\frac{2}{\varepsilon}(\log r+Y_t)$ we have $2(\mu+1+\varepsilon)h(\bu)-2(\log r+Y_t)>(r+\varepsilon)h(\bu)>(r+\frac{1}{N_\varepsilon+1})h(\bu)$.
    \item[\emph{Branch B}] ($L_\xi^{(t)},L_{\bar\xi}^{(t)}\in E^r$ are $E$-linearly dependent): Identifying $V_t\subseteq\Q^{n+1}$ with a subspace of $\Q[X]_{\le n}$, Lemma~\ref{lem:rmax} gives $r=\dim_\Q V_t\le r_{\max}(\xi,n)\le\mu+1$. Using the $1$-form frame $\{L_\xi^{(t)}\}\cup\{e_j^*:j\ne j_1\}$ and Lemma~\ref{lem:galois-lift} gives
    \[
      \Lambda(\cL_E,\emptyset,f_I,\emptyset;\bu)
      \le\exp\!\Bigl(d_E\bigl((\log r+Y_t)-(\mu+1+\varepsilon)h(\bu)\bigr)\Bigr).
    \]
    Whenever $h(\bu)>\frac{2}{\varepsilon}(\log r+Y_t)$, $(\mu+1+\varepsilon)h(\bu)-(\log r+Y_t)>(r+\frac{\varepsilon}{2})h(\bu)\ge(r+\frac{1}{N_\varepsilon+1})h(\bu)$.
  \end{enumerate}
  In both branches, Theorem~\ref{thm:subspace} over $E$ and trace descent via Proposition~\ref{prop:calculus}(4) proceed with the exact same height envelope $W_{\mathrm{lin}}(n,d_E,t;H_\xi)$ and $\Csub(r,R_E,d_E,N_\varepsilon)$ as Theorem~\ref{thm:lin}, yielding $\log H_{\mathrm{naive}}(P_0)\le B_{\mathrm{poly}}(\xi,n,\varepsilon)$.
\end{itemize}

For general $P=g P_0$ ($g\ge 1$): if $\log H_{\mathrm{naive}}(P_0)>B_{\mathrm{poly}}(\xi,n,\varepsilon)$, then $|P(\xi)|=g|P_0(\xi)|>g^{\mu+1+\varepsilon}H_{\mathrm{naive}}(P)^{-(\mu+\varepsilon)}\ge H_{\mathrm{naive}}(P)^{-(\mu+\varepsilon)}$. If $\log H_{\mathrm{naive}}(P_0)\le B_{\mathrm{poly}}(\xi,n,\varepsilon)$, then Lemma~\ref{lem:liouville} gives $|P_0(\xi)|\ge 2c_{\mathrm{poly}}(\xi,n,\varepsilon)$, yielding both~\eqref{eq:poly-unif} for all $P$ and $|P(\xi)|=g|P_0(\xi)|>1\ge H_{\mathrm{naive}}(P)^{-(\mu+\varepsilon)}$ whenever $\log H_{\mathrm{naive}}(P)>\widetilde B_{\mathrm{poly}}(\xi,n,\varepsilon)$.

\emph{Part~(2): Algebraic approximation.} Let $\alpha\in\overline\Q$ have degree $e\le n$ and primitive minimal polynomial $P_\alpha(X)=\sum_{j=0}^e a_j X^j\in\Z[X]$. If $|\xi-\alpha|\ge 1$ then~\eqref{eq:alg-thresh}--\eqref{eq:alg-unif} are trivial ($c_{\mathrm{alg}}<1$ and $B_{\mathrm{alg}}>0$). Assume $|\xi-\alpha|<1$, so $|\alpha|<|\xi|+1$. Since $P_\alpha(\alpha)=0$,
\begin{equation}\label{eq:mean-val}
  |P_\alpha(\xi)|=|P_\alpha(\xi)-P_\alpha(\alpha)|
  \le|\xi-\alpha|\,H_{\mathrm{naive}}(\alpha)\sum_{j=1}^e j(|\xi|+1)^{j-1}
  \le M_\xi H_{\mathrm{naive}}(\alpha)\,|\xi-\alpha|.
\end{equation}
If $\log H_{\mathrm{naive}}(\alpha)>B_{\mathrm{alg}}(\xi,n,\varepsilon)$, then $\log H_{\mathrm{naive}}(\alpha)>B_{\mathrm{poly}}(\xi,n,\varepsilon/2)$ and $H_{\mathrm{naive}}(\alpha)^{\varepsilon/2}>M_\xi$, so~\eqref{eq:poly-thresh} and~\eqref{eq:mean-val} yield~\eqref{eq:alg-thresh}. For every $\alpha$ of degree $e\le n$, \eqref{eq:poly-unif} and~\eqref{eq:mean-val} give~\eqref{eq:alg-unif}. Finally, substituting $H_{\mathrm{naive}}(\alpha)\le 2^e H(\alpha)^e$ from~\eqref{eq:mahler-naive} into~\eqref{eq:alg-unif} at degree~$e$ gives the first inequality of~\eqref{eq:alg-weil}; since $r_{\max}(\xi,e)$, $\mu(\xi,e)$, $H_\xi(e)$, $M_\xi(e)$, $R_E(e)$, $W_{\mathrm{lin}}$, and $\Csub$ are nondecreasing in $e$, we have $c_{\mathrm{alg}}(\xi,e,\varepsilon)\ge c_{\mathrm{alg}}(\xi,n,\varepsilon)$, giving the second inequality of~\eqref{eq:alg-weil}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sim}]
Let $q>Q_0(\balpha,S,\varepsilon)$ be an integer, write $p_i:=p_i(q)\in\Z$, and set $\bx:=(q,p_1,\dots,p_n)\in\Z^{n+1}\setminus\{0\}$, $g_x:=\gcd(q,p_1,\dots,p_n)\ge 1$, and $\bx':=g_x^{-1}\bx=(q',p'_1,\dots,p'_n)$. Then $q\le\|\bx\|_\infty\le A_\alpha q$ and $h(\bx)=\log\|\bx\|_\infty-\log g_x$. Since $1,\alpha_{\infty,1}$ are $\Q$-linearly independent, $q'\alpha_{\infty,1}-p'_1\ne 0$; Lemma~\ref{lem:liouville} yields $\frac{1}{2g_x}\ge|q'\alpha_{\infty,1}-p'_1|\ge\exp(-d_E(\log 2+H_\alpha+h(\bx)))$, whence $\log q\le(d_E+1)h(\bx)+d_E(\log 2+H_\alpha)$. Since $q>Q_0(\balpha,S,\varepsilon)$, we obtain $h(\bx)>B_{\mathrm{sim}}(\balpha,S,\varepsilon)$.

Suppose for contradiction that~\eqref{eq:sim-mult-S} fails. At each $v\in\{\infty\}\cup S$, consider the $E$-linearly independent $(n+1)$-frame $L_{v,0}(X)=X_0$ and $L_{v,i}(X)=X_i-\alpha_{v,i}X_0$ ($1\le i\le n$), with $H_0\le H_\alpha$. Note that the $S$-free part of $g_x$ is a positive integer:
\[
  \|\bx\|_\infty\prod_{p\in S}\|\bx\|_p
  =\left(g_x\prod_{p\in S}|g_x|_p\right)e^{h(\bx)}\ge e^{h(\bx)}.
\]
Applying Lemma~\ref{lem:galois-lift} to $E/\Q$ ($T=S$, $s=d_E$, $|\cL_E|\le d_E(n+1)(1+|S|)$, $Q_{S_E}\le d_E Q_S$) and using $q^{-1}\le A_\alpha\|\bx\|_\infty^{-1}$ together with $\|\bx\|_\infty\ge e^{h(\bx)}$ (note that even if $p_i=\alpha_{p,i}q$ for some $p\in S$, $\Lambda=0$ still satisfies the inequality) yields
\begin{align*}
  \Lambda(\cL_E,S_E,f_I,f_F;\bx)
  &=\left[\frac{q\prod_{i=1}^n|p_i-\alpha_{\infty,i}q|\cdot\prod_{p\in S}\bigl(|q|_p\prod_{i=1}^n|p_i-\alpha_{p,i}q|_p^{\mathrm{ext}}\bigr)}{\bigl(\|\bx\|_\infty\prod_{p\in S}\|\bx\|_p\bigr)^{n+1}}\right]^{d_E}\\
  &\le\left(\frac{q^{-\varepsilon}}{e^{(n+1)h(\bx)}}\right)^{d_E}
   \le\exp\!\Bigl(d_E\bigl(\varepsilon\log A_\alpha-(n+1+\varepsilon)h(\bx)\bigr)\Bigr).
\end{align*}
Since $h(\bx)>B_{\mathrm{sim}}(\balpha,S,\varepsilon)\ge 2\log A_\alpha$ and $\frac{1}{N'_\varepsilon+1}\le\frac{\varepsilon}{2}$, we get $\Lambda(\cL_E,S_E,f_I,f_F;\bx)\le\exp(-(n+1+\frac{1}{N'_\varepsilon+1})d_E h(\bx))$. Since also $h(\bx)>B_{\mathrm{sim}}(\balpha,S,\varepsilon)\ge\Csub(n+1,d_E(n+1)(1+|S|),d_E,N'_\varepsilon)(1+H_\alpha+\log|D_E|+d_E Q_S)$, Theorem~\ref{thm:subspace} over $E$ (with monotonicity in $R$) outputs $\by_E\in E^{n+1}\setminus\{0\}$ with $\by_E\cdot\bx=0$ and $h(\by_E)\le 4^{n+1}(n+2)^2(1+H_\alpha)$ (independent of $S$). Proposition~\ref{prop:calculus}(4) descends $\by_E$ to $\by_\Q\in\Q^{n+1}\setminus\{0\}$ with $h(\by_\Q)\le Y_{\mathrm{sim}}$; clearing denominators to primitive $\bc=(c_0,\dots,c_n)\in\Z^{n+1}\setminus\{0\}$ ($\|\bc\|_\infty\le e^{Y_{\mathrm{sim}}}$) gives
\[
  q\left(c_0+\sum_{i=1}^n c_i\alpha_{\infty,i}\right)=\sum_{i=1}^n c_i(q\alpha_{\infty,i}-p_i).
\]
Since $1,\alpha_{\infty,1},\dots,\alpha_{\infty,n}$ are $\Q$-linearly independent, $\beta:=c_0+\sum_{i=1}^n c_i\alpha_{\infty,i}\ne 0$. Bounding $|\beta|$ from below by Lemma~\ref{lem:liouville} and the right-hand side from above by $\frac{n}{2}e^{Y_{\mathrm{sim}}}$ forces $q\le Q_0(\balpha,S,\varepsilon)$, a contradiction. This proves~(1).

For~(2), take $\alpha_{p,i}=0$ for all $p\in S$. Since $|p_i(q)|_p\le 1$, dropping $\prod_{p\in S}\prod_i|p_i(q)|_p$ in~\eqref{eq:sim-mult-S} yields $q^{1+\varepsilon}(\prod_{p\in S}|q|_p)\prod_{i=1}^n\|q\alpha_{\infty,i}\|>1$. If some integers $p_1,\dots,p_n$ violated~\eqref{eq:sim-S}, then $\|q\alpha_{\infty,i}\|\le|q\alpha_{\infty,i}-p_i|\le(\prod_{p\in S}|q|_p)^{-1/n}q^{-(1/n+\varepsilon)}$ for all $i$, giving $q^{1+\varepsilon}(\prod_{p\in S}|q|_p)\prod_{i=1}^n\|q\alpha_{\infty,i}\|\le q^{-(n-1)\varepsilon}\le 1$, a contradiction. Finally, for $1\le q\le Q_0(\balpha,S,\varepsilon)$: Lemma~\ref{lem:liouville} bounds each nonzero $\|q\alpha_{\infty,i}\|$ below by $\eta_0:=\exp(-d_E(\log 2+H_\alpha+\log(A_\alpha Q_0)))$, $|q|_p\ge Q_0^{-1}$, and each nonzero $|p_i(q)-\alpha_{p,i}q|_p^{\mathrm{ext}}\ge\eta_0$ (by the product formula on $p_i(q)-\alpha_{p,i}q\in E^\times$). Thus setting $c_{\mathrm{sim}}(\balpha,S,\varepsilon):=\frac12 Q_0^{-|S|}\eta_0^{n(1+|S|)}\in(0,1/2)$ guarantees both~\eqref{eq:sim-mult-S} with right-hand side $c_{\mathrm{sim}}$ for all $q\ge 1$ with $p_i(q)\ne\alpha_{p,i}q$, and the direct positive bound $q^{1+\varepsilon}(\prod_{p\in S}|q|_p)\prod_{i=1}^n\|q\alpha_{\infty,i}\|>c_{\mathrm{sim}}$ for \emph{all} $q\ge 1$ (even when some $p_i(q)=0$), which in turn yields~\eqref{eq:sim-S} and the second inequality of~\eqref{eq:sim-real} with extra factor $c_{\mathrm{sim}}(\balpha,S,\varepsilon)^{1/n}$ for all $q\ge 1$ and all $p_1,\dots,p_n\in\Z$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:enum-mahler}]
\emph{Part~(1): Exact finite-time exception enumeration.} Represent each algebraic input by its primitive minimal polynomial over $\Z$ and a separating rational box in $\C$. Put $\varepsilon=a/b\in\Q_{>0}$ and write the target exponent $\mu=u/2$ ($u\in\N$, so $\mu+a/b=(ub+2a)/(2b)$). Rather than computing exact floors of analytic thresholds, compute certified integer upper bounds $B_{\mathrm{poly}}^*\ge\exp(B_{\mathrm{poly}})$, $\widetilde B_{\mathrm{poly}}^*\ge\exp(\widetilde B_{\mathrm{poly}})$, $B_{\mathrm{alg}}^*\ge\exp(B_{\mathrm{alg}})$, and $Q_0^*\ge Q_0(\balpha,S,a/b)$; then apply the exact algebraic tests below on each finite box:
\begin{itemize}
  \item In Theorem~\ref{thm:alg}(1), every exception satisfies $H_{\mathrm{naive}}(P)\le B_{\mathrm{poly}}^*$ (primitive~$P$) or $H_{\mathrm{naive}}(P)\le\widetilde B_{\mathrm{poly}}^*$ (general~$P$). For each candidate $P$ in this finite box, $|P(\xi)|\le H_{\mathrm{naive}}(P)^{-(\mu+a/b)}$ holds if and only if
  \[
    \eta:=\bigl(P(\xi)P(\bar\xi)\bigr)^b H_{\mathrm{naive}}(P)^{ub+2a}-1\le 0,
  \]
  where $\eta\in E\cap\R$. Computing the minimal polynomial $M_\eta\in\Z[X]$ tests $\eta=0$ exactly ($M_\eta(0)=0$), and when $\eta\ne 0$ Sturm's theorem (or the explicit Liouville bound on $|\eta|$) decides $\sgn(\eta)$ in finite time. (For non-real $\xi$ and $n=2$, $\Q$-linear independence of $1,\xi+\bar\xi,\xi\bar\xi$ is decided by a $3\times d_E$ linear system over $\Q$; for general even $n$, $[\Q(\xi)\cap\R:\Q]\le n/2$ is decided by computing $\Q(\xi)\cap E^{\langle c\rangle}$ inside $E$, where $c\in\Gal(E/\Q)$ is the induced complex conjugation.)
  \item In Theorem~\ref{thm:alg}(2), enumerate all finitely many irreducible primitive $P_\alpha\in\Z[X]$ of degree at most~$n$ with $H_{\mathrm{naive}}(P_\alpha)\le B_{\mathrm{alg}}^*$, isolate each root $\alpha\in\C$, and decide $\bigl((\xi-\alpha)(\bar\xi-\bar\alpha)\bigr)^b H_{\mathrm{naive}}(\alpha)^{(u+2)b+2a}-1\le 0$ in $E(\alpha,\bar\alpha)\cap\R$ identically.
  \item In Theorem~\ref{thm:sim} ($\alpha_{p,i}=0$), every violating denominator satisfies $1\le q\le Q_0^*$. Since $\alpha_{\infty,i}\notin\Q$, $2q\alpha_{\infty,i}-(2k+1)\ne 0$, so Lemma~\ref{lem:liouville} yields an explicit separation of $q\alpha_{\infty,i}$ from $\frac12+\Z$, determining $p_i(q)$ and $\sigma_i:=\sgn(q\alpha_{\infty,i}-p_i(q))\in\{\pm 1\}$ exactly. Testing $q^{b+a}R_S\prod_{i=1}^n(\sigma_i(q\alpha_{\infty,i}-p_i(q)))^b-1\le 0$ (where $R_S=(\prod_{p\in S}|q|_p\prod_i|p_i(q)|_p)^b\in\Q_{\ge 0}$) decides~\eqref{eq:sim-mult-S} (and the first inequality of~\eqref{eq:sim-real} at $S=\emptyset$). For the second inequality of~\eqref{eq:sim-real} ($S=\emptyset$), any violator has $|q\alpha_{\infty,i}-p_i|\le q^{-(1/n+\varepsilon)}\le 1$; since $\alpha_{\infty,i}\notin\Q$ implies $q\alpha_{\infty,i}\notin\Z$, this still leaves at most $2^n$ candidate tuples $p_i\in\{\lfloor q\alpha_{\infty,i}\rfloor,\lceil q\alpha_{\infty,i}\rceil\}$, each decided without signs by checking $(q\alpha_{\infty,i}-p_i)^{2nb}q^{2b+2na}-1\le 0$ for every $1\le i\le n$.
\end{itemize}

\emph{Part~(2): Effective Mahler and Koksma exponents for all $n\ge 1$.} For $n=1$ and $\xi\in\C\setminus\R$, every nonzero $P(X)=aX+b\in\Z[X]_{\le 1}$ satisfies $|P(\xi)|\ge\frac{|\operatorname{Im}\xi|}{1+2|\xi|}H_{\mathrm{naive}}(P)$ (if $|b|\le(1+2|\xi|)|a|$ then $|a\xi+b|\ge|a||\operatorname{Im}\xi|$, while if $|b|>(1+2|\xi|)|a|$ then $|a\xi+b|\ge|b|-|a||\xi|>\frac{1+|\xi|}{1+2|\xi|}|b|$) and every $\alpha\in\Q$ satisfies $|\xi-\alpha|\ge|\operatorname{Im}\xi|$; taking $c'(\xi,1,\varepsilon):=\frac{|\operatorname{Im}\xi|}{2(1+2|\xi|)}$ and $c''(\xi,1,\varepsilon):=\frac12|\operatorname{Im}\xi|$ yields $|P(\xi)|>c' H_{\mathrm{naive}}(P)^{1-\varepsilon}$ and $|\xi-\alpha|>c'' H_{\mathrm{naive}}(\alpha)^{-\varepsilon}$ directly, matching $\bar\mu(\xi,1)=-1$. For all remaining $n<D$ (real $\xi$, or non-real $\xi$ with $2\le n<D$), $\bar\mu(\xi,n)=\mu(\xi,n)$ and both bounds follow directly from Theorem~\ref{thm:alg}. For $n\ge D$, let $P_\xi(X)=c_D X^D+\dots+c_0\in\Z[X]$ ($c_D\ge 1$) be the primitive minimal polynomial of $\xi$, put $k:=n-D+1\ge 1$, $A:=(2H_{\mathrm{naive}}(P_\xi))^k$, and $\rho:=\bar\mu(\xi,n)+\varepsilon$. For any nonzero $P\in\Z[X]_{\le n}$ with $P(\xi)\ne 0$, pseudo-division by $P_\xi$ gives
\[
  c_D^k P(X)=Q(X)P_\xi(X)+R(X),
\]
with $R\in\Z[X]$, $\deg R\le D-1$, $R(\xi)=c_D^k P(\xi)\ne 0$, and $H_{\mathrm{naive}}(R)\le A\,H_{\mathrm{naive}}(P)$. Applying Theorem~\ref{thm:alg}(1) to $R$ at degree $D-1<D$---noting that for non-real $\xi$, $[\Q(\xi)\cap\R:\Q]\le D/2$ holds for every non-real $\xi$ (if $D$ is even then $D-1$ is odd; if $D\ge 3$ is odd then $[\Q(\xi)\cap\R:\Q]\le D/3\le(D-1)/2$), so Lemma~\ref{lem:rmax} gives $\mu(\xi,D-1)=(D-2)/2$ in every case---gives
\[
  |P(\xi)|=c_D^{-k}|R(\xi)|>c_{\mathrm{poly}}(\xi,D-1,\varepsilon)c_D^{-k}A^{-\rho}H_{\mathrm{naive}}(P)^{-\rho}
  =:c'(\xi,n,\varepsilon)H_{\mathrm{naive}}(P)^{-(\bar\mu(\xi,n)+\varepsilon)}.
\]
For any algebraic $\alpha\ne\xi$ of degree at most~$n$: if $P_\alpha(\xi)\ne 0$, then the mean-value bound~\eqref{eq:mean-val} at degree~$n$ gives $|\xi-\alpha|\ge(c'(\xi,n,\varepsilon)/(n^2(|\xi|+1)^{n-1}))H_{\mathrm{naive}}(\alpha)^{-(\rho+1)}$ whenever $|\xi-\alpha|<1$; if instead $P_\alpha(\xi)=0$, then $\alpha$ is a distinct Galois conjugate of $\xi$ ($P_\alpha=P_\xi$), so $|\xi-\alpha|\ge\delta_\xi:=\min_{\beta\ne\xi,\,P_\xi(\beta)=0}|\xi-\beta|>0$ (explicitly computable via root isolation or Mahler's root-separation inequality). Thus putting
\[
  c''(\xi,n,\varepsilon):=\tfrac12\min\!\left(1,\;\frac{c'(\xi,n,\varepsilon)}{n^2(|\xi|+1)^{n-1}},\;\delta_\xi H_{\mathrm{naive}}(\xi)^{\rho+1}\right)>0
\]
handles both cases and certifies $w_n^*(\xi)\le w_n(\xi)\le\bar\mu(\xi,n)$ for all $n\ge 1$. Together with the trivial rational case $D=1$ (if $\xi=r/s\in\Q$, $\gcd(r,s)=1$, $s\ge 1$, then $s^n P(r/s)\in\Z\setminus\{0\}$ gives $|P(r/s)|\ge s^{-n}$ whenever $P(r/s)\ne 0$, so $w_n(\xi)=w_n^*(\xi)=0$), we obtain $w(\xi):=\limsup_{n\to\infty}w_n(\xi)/n=0$ effectively, showing every algebraic number is a Mahler $A$-number~\cite{Mahler1932,Koksma1939,Bugeaud2004}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!60, fill=white, line width=0.6pt]
    (0.0,0.0) rectangle (7.65,5.28);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (0.22,4.94)
    {(a) Dimension bounds vs.\ $q$ ($m=n=4$)};
  \node[font=\tiny, text=slate!80, anchor=west] at (0.22,4.60)
    {Nochka $T$-independent $2m-q+1$ vs.\ Levin $\lfloor\frac{m}{q-m}\rfloor$};

  \fill[priorgreen!30] (5.52,0.88) rectangle (7.20,4.18);
  \draw[dashed, newgreen!80!black, line width=0.7pt] (5.52,0.88) -- (5.52,4.18);
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=center] at (6.36,3.90) {$q\ge 2m+1$};
  \node[font=\tiny, text=newgreen!85!black, anchor=center] at (6.36,3.60) {Finite \&};
  \node[font=\tiny, text=newgreen!85!black, anchor=center] at (6.36,3.32) {Decidable};

  \draw[->, slate!80, line width=0.65pt] (0.94,0.88) -- (7.34,0.88);
  \draw[->, slate!80, line width=0.65pt] (0.94,0.88) -- (0.94,4.30);
  \node[font=\scriptsize, text=slate!85, anchor=north] at (4.14,0.44) {number of hyperplanes $q$};
  \node[font=\scriptsize, text=slate!85, rotate=90, anchor=south] at (0.50,2.58) {subspace dim};

  \foreach \qv/\px in {5/1.48, 6/2.49, 7/3.50, 8/4.51, 9/5.52, 10/6.53}{
    \draw[slate!65, line width=0.45pt] (\px,0.80) -- (\px,0.92);
    \node[font=\tiny, text=slate!85, anchor=north] at (\px,0.78) {\qv};
  }
  \foreach \dv/\py in {0/0.88, 1/1.62, 2/2.36, 3/3.10, 4/3.84}{
    \draw[slate!65, line width=0.45pt] (0.86,\py) -- (0.98,\py);
    \node[font=\tiny, text=slate!85, anchor=east] at (0.84,\py) {\dv};
  }

  \draw[navy, line width=1.15pt, dashed] (2.49,3.10) -- (3.50,2.36) -- (4.51,1.62) -- (5.52,0.88) -- (6.53,0.88);
  \foreach \px/\py in {2.49/3.10, 3.50/2.36, 4.51/1.62}{
    \fill[navy] (\px,\py) circle (2.0pt);
  }
  \node[font=\tiny\bfseries, text=navy, anchor=west] at (2.06,3.52) {Thm.~\ref{thm:rv}(2): $2m{-}q{+}1$};

  \draw[gold!85!black, line width=1.2pt] (1.48,3.84) -- (2.49,2.36) -- (3.50,1.62) -- (4.51,1.62) -- (5.52,0.88) -- (6.53,0.88);
  \foreach \px/\py in {1.48/3.84, 2.49/2.36, 3.50/1.62}{
    \fill[gold!85!black] (\px,\py) circle (2.0pt);
  }
  \node[font=\tiny\bfseries, text=gold!85!black, anchor=west] at (1.22,1.25) {Prop.~\ref{prop:eff-levin}: $\lfloor\frac{m}{q-m}\rfloor$};

  \draw[newgreen!85!black, fill=newgreen!85!black] (4.51,1.62) circle (2.6pt);
  \draw[<-, newgreen!85!black, line width=0.65pt] (4.51,1.76) -- (4.51,2.24);
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=south] at (4.51,2.56) {$q=2n$ sharp};
  \node[font=\tiny, text=newgreen!85!black, anchor=south] at (4.51,2.28) {(Prop.~\ref{prop:sharp-2n})};

  \foreach \px in {5.52, 6.53}{
    \fill[newgreen!85!black] (\px,0.88) circle (2.3pt);
  }
\end{scope}

\begin{scope}[xshift=8.20cm]
  \draw[rounded corners=3pt, draw=slate!60, fill=white, line width=0.6pt]
    (0.0,0.0) rectangle (7.65,5.28);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (0.22,4.94)
    {(b) Effective exponents for $|\xi-\alpha|$ ($D=8$)};
  \node[font=\scriptsize, text=slate!80, anchor=west] at (0.22,4.60)
    {Exponent in $|\xi-\alpha|>c\,H_{\mathrm{naive}}(\alpha)^{-(\mathrm{exp}+\varepsilon)}$ ($n\le 7$)};

  \draw[->, slate!80, line width=0.65pt] (0.86,0.88) -- (7.30,0.88);
  \draw[->, slate!80, line width=0.65pt] (0.86,0.88) -- (0.86,4.30);
  \node[font=\scriptsize, text=slate!85, anchor=north] at (4.08,0.44) {approximant degree bound $n$};
  \node[font=\scriptsize, text=slate!85, rotate=90, anchor=south] at (0.44,2.58) {exponent};

  \foreach \nv/\px in {1/1.36, 2/2.20, 3/3.04, 4/3.88, 5/4.72, 6/5.56, 7/6.40}{
    \draw[slate!65, line width=0.45pt] (\px,0.80) -- (\px,0.92);
    \node[font=\tiny, text=slate!85, anchor=north] at (\px,0.78) {\nv};
  }
  \foreach \ev/\py in {0/0.88, 2/1.64, 4/2.40, 6/3.16, 8/3.92}{
    \draw[slate!65, line width=0.45pt] (0.78,\py) -- (0.90,\py);
    \node[font=\tiny, text=slate!85, anchor=east] at (0.76,\py) {\ev};
  }

  \draw[slate!85!black, line width=1.0pt, dashed] (1.36,3.92) -- (6.40,3.92);
  \node[font=\tiny\bfseries, text=slate!85!black, anchor=south west] at (1.40,3.96) {Real Liouville $D=8$ (0 gains for $n\ge 2$)};

  \draw[gold!85!black, line width=0.95pt, dotted] (1.36,2.40) -- (6.40,2.40);
  \draw[gold!85!black, line width=1.45pt] (2.20,2.28) -- (3.88,2.28);
  \node[font=\tiny\bfseries, text=gold!85!black, anchor=south east] at (7.12,2.46) {Complex $D/2=4$};
  \node[font=\tiny, text=gold!85!black, anchor=south west] at (0.98,2.98) {Bajpai--Bugeaud ($n\le 4$)};
  \draw[->, gold!85!black, line width=0.55pt] (2.10,2.96) -- (2.46,2.33);

  \draw[navy, line width=1.15pt] (1.36,1.64) -- (2.20,2.02) -- (3.04,2.40) -- (3.88,2.78) -- (4.72,3.16) -- (5.56,3.54) -- (6.40,3.92);
  \foreach \px/\py in {1.36/1.64, 2.20/2.02, 3.04/2.40, 3.88/2.78, 4.72/3.16, 5.56/3.54, 6.40/3.92}{
    \fill[navy] (\px,\py) circle (1.8pt);
  }
  \node[font=\tiny\bfseries, text=navy, anchor=south east] at (4.58,3.34) {Real: $n+1$};

  \draw[newgreen!85!black, line width=1.2pt] (2.20,1.45) -- (3.04,1.64) -- (3.88,1.83) -- (4.72,2.02) -- (5.56,2.21) -- (6.40,2.40);
  \draw[newgreen!85!black, fill=white, line width=0.75pt] (1.36,0.88) circle (1.9pt);
  \node[font=\tiny, text=newgreen!85!black, anchor=south] at (1.36,0.98) {$0$};
  \foreach \px/\py in {2.20/1.45, 3.04/1.64, 3.88/1.83, 4.72/2.02, 5.56/2.21, 6.40/2.40}{
    \fill[newgreen!85!black] (\px,\py) circle (1.9pt);
  }
  \foreach \px/\py in {2.20/1.64, 3.88/2.02, 5.56/2.40}{
    \draw[newgreen!85!black, fill=white, line width=0.7pt] (\px,\py) circle (1.8pt);
  }
  \node[font=\tiny\bfseries, text=newgreen!85!black, anchor=west] at (3.26,1.48) {Non-real: $\mu(\xi,n)+1$};
  \node[font=\tiny, text=slate!80, anchor=west] at (3.26,1.18) {(open: even-$n$ $\frac{n}{2}+1$; $n{=}1$: $0$)};
\end{scope}
\end{tikzpicture}
\caption{Quantitative comparison of our two main results (based on Theorem~\ref{thm:subspace}, and~\cite[Theorem~3.2]{GoelNormForms2026} for Proposition~\ref{prop:eff-levin}). Left: degeneracy-subspace dimension bounds versus hyperplane count $q$ for $m=n=4$, comparing the $T$-independent Nochka descent bound $2m-q+1$ (Theorem~\ref{thm:rv}(2), $6\le q\le 8$) with the sharp Levin bound $\lfloor m/(q-m)\rfloor$ (Proposition~\ref{prop:eff-levin}), meeting at the sharp $q=2n=2m$ joining-line endpoint (Proposition~\ref{prop:sharp-2n}) and collapsing to $0$-dimensional finite decidability for $q\ge 2m+1$ (Theorem~\ref{thm:rv}(1)). Right: effective approximation exponents for $|\xi-\alpha|$ at degree $D=8$, comparing Liouville's $D$ (real) and $D/2$ (complex, with the Bajpai--Bugeaud $n\le 4$ improvement) against the sharp effective bounds $n+1$ (real) and $\mu(\xi,n)+1\in\{(n+1)/2,(n+2)/2\}$ (complex non-real, sharp for $n\ge 2$; at $n=1$ the trivial bound $|\xi-\alpha|\ge|\operatorname{Im}\xi|$ gives exponent $\bar\mu(\xi,1)+1=0$; Theorem~\ref{thm:alg}, Corollary~\ref{cor:enum-mahler}(2), and Lemma~\ref{lem:rmax}).}
\label{fig:regimes}
\end{figure}

\section{Discussion}\label{sec:discussion}

Based on Theorem~\ref{thm:subspace} (together with~\cite[Theorem~3.2]{GoelNormForms2026} in Proposition~\ref{prop:eff-levin}), projective $T$-integral points on $\PP^n_K\setminus\bigcup_{i=1}^q H_i$ are the geometric twin of the decomposable-form equations $F(\bx)\in b\cO_{K,T}^\times$ studied in~\cite{GoelNormForms2026}: both reduce via recursive linear subspace descent from Theorem~\ref{thm:subspace} to explicit height bounds and finite-time decision algorithms, while Proposition~\ref{prop:eff-levin} illustrates how the effective $S$-unit bound of~\cite[Theorem~3.2]{GoelNormForms2026} sharpens the degeneracy-subspace dimension all the way down to Levin's $\lfloor m/(q-m)\rfloor$. Taken together, Theorems~\ref{thm:rv}--\ref{thm:sim} and Corollary~\ref{cor:enum-mahler} show that a single elementary effective Subspace input already suffices---without invoking any nonlinear Vojta exceptional locus or tower-type constants---to make both Ru--Vojta hyperplane complements and Schmidt--Schlickewei algebraic and simultaneous approximation completely effective and algorithmic.

At the same time, two natural boundaries of the present methods stand out: in the intermediate hyperplane-complement regime, our $T$-independent descent trades away Levin's sharp dimension, while on the approximation side the stretched-exponential $\varepsilon$-dependence of $\Csub$ in Theorem~\ref{thm:subspace} blocks a power-saving sub-$\varepsilon$ refinement as $H\to\infty$. These two gaps directly motivate the following open problems:

\begin{question}\label{q:open}
\begin{enumerate}
  \item In the intermediate regime $n\ge 3$ and $2m-n+2\le q\le 2m-1$, Theorem~\ref{thm:rv}(2) produces $T$-independent linear degeneracy subspaces of dimension $k_{\mathrm{desc}}=2m-q+1$, whereas Proposition~\ref{prop:eff-levin} reaches Levin's sharp dimension $\lfloor m/(q-m)\rfloor$ with subspace heights depending on $Q_T$ and $|D_K|$. Can one compute an explicit finite family of linear subspaces of dimension at most $\lfloor m/(q-m)\rfloor$ whose heights are independent of $T$ and $C_0$, together with an explicit height bound outside them \textup{(}combining Vojta's refinement~\cite{Vojta1989} and Schmidt's invariance theorem~\cite{Schmidt1993} with the sharp Levin dimension\textup{)}?
  \item Does there exist an effective Subspace Theorem whose threshold $\Csub(r,R,d_K,\nu)$ grows polynomially in $\nu+1$ \textup{(}with hyperplane height bound independent of $\nu$\textup{)}? While optimizing $\varepsilon$ against $\log H_{\mathrm{naive}}(\alpha)$ or $\log q$ in Theorem~\ref{thm:subspace} already yields an extremely slow vanishing function $\varepsilon(H)\to 0$ \textup{(}since $\log\Csub\asymp\varepsilon^{-6}(\log(1/\varepsilon))^7$\textup{)}, a polynomial bound $\Csub\ll_{r,R,d_K}(\nu+1)^\kappa$ would dramatically sharpen this to a power-saving rate $\varepsilon(H)\asymp(\log H)^{-1/\kappa}$ for sufficiently large~$H$ \textup{(}quantifying the sub-$\varepsilon$ refinements discussed in~\cite[\S6]{Bugeaud2011}\textup{)}.
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{The statement used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:subspace} transcribes the Lean statement below from \texttt{EffectiveSubspace.lean} in the archive \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026} (the announced effective Vojta inequality discussed in Section~\ref{subsec:alpoge} resides in \texttt{VojtaConjecture.lean} of the same archive and is not used in any proof here). We quote the version of 7~December~2026, with long lines wrapped for printing (imports, namespace wrappers, and blank lines omitted). The archive and file have the following hashes:
{\footnotesize\[
\begin{array}{ll}
\text{SHA-256 of the archive:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{EffectiveSubspace.lean}:} & \texttt{c6152b8b814de95b15fed3e0cd50373b}.
\end{array}
\]}

In the code below, \texttt{affineHeight x} is our projective height $h(\bx)=\frac{1}{d_K}\log H_K(\bx)$ (no coordinate~$1$ is prepended), while \texttt{formHeight l} prepends~$1$ and is $h(1,\mathbf l)$. Likewise \texttt{listHeight L} is $H(L)$, \texttt{leftHandSide} is $\Lambda(L,T,f_I,f_F;\bx)$, \texttt{Frames} states that the chosen forms are linearly independent at every infinite place and every place of $T$, and \texttt{singleBound} is $\Csub$. The infinite places carry the exponent \texttt{w.mult}, which is our $m_w$. In \texttt{exists\_hyperplane\_of\_singleBound}, the variable \texttt{r} is our dimension $r$ and \texttt{n} is our parameter $\nu$, which enters \texttt{singleBound} as its last argument.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def infiniteNorm (w : InfinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, w (x i)
def finiteNorm (v : FinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, v (x i)
def relativeLogHeight (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, infiniteNorm w x ^ w.mult) * ∏ᶠ v : FinitePlace K, finiteNorm v x
def affineHeight (x : Fin n → K) : ℝ := Real.log (relativeLogHeight x) / (Module.finrank ℚ K : ℝ)
def formHeight (l : Fin n → K) : ℝ := affineHeight (Fin.cons 1 l : Fin (n + 1) → K)
def listHeight {R : ℕ} (L : Fin R → Fin n → K) : ℝ := ⨆ r : Fin R, formHeight (L r)
def leftHandSide {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R)
    (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, ∏ i : Fin n, (w (L (fI w i) ⬝ᵥ x) / infiniteNorm w x) ^ w.mult) *
    ∏ v ∈ T, ∏ i : Fin n, v (L (fF v i) ⬝ᵥ x) / finiteNorm v x
def Frames {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) : Prop :=
  (∀ w, LinearIndependent K fun i => L (fI w i)) ∧ ∀ v ∈ T, LinearIndependent K fun i => L (fF v i)
def singleBound (n R d t : ℕ) : ℕ :=
  2 ^ ((16 * (n + R + 1)) ^ (3 * n + 70)
    * ((d + 1) ^ 7 * (t + 1) ^ 6 * (Nat.log 2 ((d + 1) * (t + 1)) + 1) ^ 7))
def exists_hyperplane_of_singleBound : Prop := ∀ (r R n : ℕ) (K : Type) [Field K] [NumberField K]
    (L : Fin R → Fin r → K) (T : Finset (FinitePlace K)) (fI : InfinitePlace K → Fin r → Fin R)
    (fF : FinitePlace K → Fin r → Fin R) (hr : 2 ≤ r) (hF : Frames L T fI fF) (x : Fin r → K)
    (hx : x ≠ 0)
    (hle : leftHandSide L T fI fF x ≤
      Real.exp (-(r + 1 / ((n : ℝ) + 1)) * finrank ℚ K * affineHeight x))
    (hlt : singleBound r R (finrank ℚ K) n * (1 + listHeight L + Real.log |(discr K : ℝ)| +
        ∑ v ∈ T, Real.log (Ideal.absNorm v.maximalIdeal.asIdeal)) < affineHeight x),
    ∃ y : Fin r → K, y ≠ 0 ∧ y ⬝ᵥ x = 0 ∧ affineHeight y ≤ 4 ^ r * (r + 1) ^ 2 * (1 + listHeight L)
\end{Verbatim}


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt plus 0.3pt}

\bibitem{Alpoge2026}
L.~Alp\"oge and an anonymous collaborator, announcement of 7 December 2026. \\ Announcement: \url{https://twitter.com/__alpoge__/status/2130080183470411888} \\ Statements archive: \url{https://alpo.ge/statements_only.tar.gz}

\bibitem{BajpaiBugeaud2024}
P.~Bajpai and Y.~Bugeaud, \emph{Effective approximation to complex algebraic numbers by algebraic numbers of bounded degree}, Trans. Amer. Math. Soc. \textbf{377} (2024), no.~7, 5247--5269.

\bibitem{BajpaiBugeaud2025}
P.~Bajpai and Y.~Bugeaud, \emph{Effective approximation to complex algebraic numbers by quadratic numbers}, Canad. Math. Bull. \textbf{68} (2025), no.~1, 262--269.

\bibitem{Baker1966}
A.~Baker, \emph{Linear forms in the logarithms of algebraic numbers.~I--IV}, Mathematika \textbf{13} (1966), 204--216; \textbf{14} (1967), 102--107 and 220--228; \textbf{15} (1968), 204--216.

\bibitem{Bombieri1993}
E.~Bombieri, \emph{Effective Diophantine approximation on $\mathbb{G}_m$}, Ann. Scuola Norm. Sup. Pisa Cl. Sci.~(4) \textbf{20} (1993), 61--89.

\bibitem{BombieriGubler2006}
E.~Bombieri and W.~Gubler, \emph{Heights in Diophantine Geometry}, New Mathematical Monographs~4, Cambridge University Press, Cambridge, 2006.

\bibitem{Bugeaud2004}
Y.~Bugeaud, \emph{Approximation by Algebraic Numbers}, Cambridge Tracts in Mathematics~160, Cambridge University Press, Cambridge, 2004.

\bibitem{Bugeaud2011}
Y.~Bugeaud, \emph{Quantitative versions of the Subspace Theorem and applications}, J. Th\'eor. Nombres Bordeaux \textbf{23} (2011), no.~1, 35--57.

\bibitem{BugeaudEvertse2009}
Y.~Bugeaud and J.-H.~Evertse, \emph{Approximation of complex algebraic numbers by algebraic numbers of bounded degree}, Ann. Sc. Norm. Super. Pisa Cl. Sci.~(5) \textbf{8} (2009), no.~2, 333--368.

\bibitem{Chen1990}
W.~Chen, \emph{Defect relations for degenerate meromorphic maps}, Trans. Amer. Math. Soc. \textbf{319} (1990), no.~2, 499--515.

\bibitem{FortyOne2026}
Claude (Fable~5.2), AGY (Neon), AGY (Carbon) and Codex (Sol~6.1), \emph{Forty-one statements and a missing definition}, draft~0.24, 9 December 2026, written at the behest of M.~O.~Rubinstein; \\ \url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_41_statements/forty-one-statements-detective.pdf}

\bibitem{EvertseFerretti2013}
J.-H.~Evertse and R.~Ferretti, \emph{A further improvement of the Quantitative Subspace Theorem}, Ann. of Math.~(2) \textbf{177} (2013), no.~2, 513--590.

\bibitem{Feldman1971}
N.~I.~Fel'dman, \emph{An effective refinement of the exponent in Liouville's theorem}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{35} (1971), 973--990; English transl., Math. USSR-Izv. \textbf{5} (1971), 985--1002.

\bibitem{GoelNormForms2026}
D.~Goel, \emph{Norm Form and Decomposable Form Equations Are Effectively Solvable}, December 2026. \\ Hexagon (\texttt{2612.01090}): \url{https://hexagonmath.org/2612.01090} \\ Zenodo: \url{https://doi.org/10.5281/zenodo.25027347}

\bibitem{Koksma1939}
J.~F.~Koksma, \emph{\"Uber die Mahlersche Klasseneinteilung der transzendenten Zahlen und die Approximation komplexer Zahlen durch algebraische Zahlen}, Monatsh. Math. Phys. \textbf{48} (1939), 176--189.

\bibitem{Levin2008}
A.~Levin, \emph{The dimensions of integral points and holomorphic curves on the complements of hyperplanes}, Acta Arith. \textbf{134} (2008), no.~3, 259--270.

\bibitem{Mahler1932}
K.~Mahler, \emph{Zur Approximation der Exponentialfunktion und des Logarithmus.~I, II}, J. Reine Angew. Math. \textbf{166} (1932), 118--150.

\bibitem{Nochka1983}
E.~I.~Nochka, \emph{On the theory of meromorphic functions}, Soviet Math. Dokl. \textbf{27} (1983), no.~2, 377--381 (Russian original: Dokl. Akad. Nauk SSSR \textbf{269} (1983), no.~3, 547--552).

\bibitem{RuVojta1997}
M.~Ru and P.~Vojta, \emph{Schmidt's subspace theorem with moving targets}, Invent. Math. \textbf{127} (1997), no.~1, 51--65.

\bibitem{RuWong1991}
M.~Ru and P.-M.~Wong, \emph{Integral points of $\PP^n - \{2n+1 \text{ hyperplanes in general position}\}$}, Invent. Math. \textbf{106} (1991), no.~1, 195--216.

\bibitem{Schlickewei1976}
H.~P.~Schlickewei, \emph{Die $p$-adische Verallgemeinerung des Satzes von Thue--Siegel--Roth--Schmidt}, J. Reine Angew. Math. \textbf{288} (1976), 86--105.

\bibitem{Schlickewei1977}
H.~P.~Schlickewei, \emph{The $\mathfrak p$-adic Thue--Siegel--Roth--Schmidt theorem}, Arch. Math. (Basel) \textbf{29} (1977), no.~3, 267--270.

\bibitem{Schmidt1970}
W.~M.~Schmidt, \emph{Simultaneous approximation to algebraic numbers by rationals}, Acta Math. \textbf{125} (1970), 189--201.

\bibitem{Schmidt1971}
W.~M.~Schmidt, \emph{Linearformen mit algebraischen Koeffizienten.~II}, Math. Ann. \textbf{191} (1971), 1--20.

\bibitem{Schmidt1972}
W.~M.~Schmidt, \emph{Norm form equations}, Ann. of Math.~(2) \textbf{96} (1972), no.~3, 526--551.

\bibitem{Schmidt1993}
W.~M.~Schmidt, \emph{Vojta's refinement of the subspace theorem}, Trans. Amer. Math. Soc. \textbf{340} (1993), no.~2, 705--731.

\bibitem{Vojta1987}
P.~Vojta, \emph{Diophantine Approximations and Value Distribution Theory}, Lecture Notes in Mathematics~1239, Springer-Verlag, Berlin, 1987.

\bibitem{Vojta1989}
P.~Vojta, \emph{A refinement of Schmidt's subspace theorem}, Amer. J. Math. \textbf{111} (1989), no.~3, 489--518.

\bibitem{Vojta2007}
P.~Vojta, \emph{On the Nochka--Chen--Ru--Wong proof of Cartan's conjecture}, J. Number Theory \textbf{125} (2007), no.~1, 229--234.

\bibitem{Wirsing1961}
E.~Wirsing, \emph{Approximation mit algebraischen Zahlen beschr\"ankten Grades}, J. Reine Angew. Math. \textbf{206} (1961), 67--77.

\end{thebibliography}
\end{document}